\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,array,url}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{pgfplots}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc,fit,backgrounds}
\pgfplotsset{compat=1.18}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Large prime factors of irreducible polynomial values},
 pdfauthor={Xiyu Hu}}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\TT}{\mathcal T}
\newcommand{\EE}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\bu}{\mathbf u}
\newcommand{\bx}{\mathbf x}
\newcommand{\bp}{\mathbf p}
\newcommand{\bz}{\mathbf z}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fp}{\mathfrak p}
\newcommand{\ol}{\overline}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Nm}{N}

\title[Large prime factors of irreducible polynomial values]
 {Large prime factors of irreducible polynomial values}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\subjclass[2020]{Primary 11N32; Secondary 11L07, 11N36, 11R04}
\keywords{Largest prime factor, polynomial values, norm forms, Chebyshev--Hooley method,
 iterated differencing, multilinear exponential sums, sum--product estimates}

\begin{document}

\begin{abstract}
Let $f\in\Z[T]$ be irreducible over $\Q$ of degree $d\ge3$. We show that there is $c_f>0$ such that a positive proportion of the integers $n\in(X,2X]$ have a prime factor of $f(n)$ exceeding $X^{1+c_f}$. No monicity or Galois-theoretic hypothesis is imposed. By a reduction of Heath-Brown it suffices to produce, for a positive proportion of $n$, a divisor of $f(n)$ of size at least $X^{1+\delta}$ composed of primes at most $X$. Earlier constructions take this divisor to be a principal norm. This leads to very short exponential sums modulo values of an index form, and their treatment needed that form to factor. We instead use the norm of a small principal ideal times $k$ auxiliary primes of degree one, chosen coprime to the index form. Each auxiliary prime enters the resulting exponential sum twice, as a periodic weight and as a factor of a modular denominator. A Cauchy--Schwarz inequality over residue classes, a relaxation from primes to integers justified by positivity, and a difference together exchange the prime for a new summation variable. After $k$ exchanges, Bourgain's sum--product estimate for arbitrary moduli gives a power saving.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For an integer $m$ with $|m|>1$ let $P^+(m)$ denote its largest prime factor, and put $P^+(\pm1)=1$. This paper proves the following statement.

\begin{theorem}\label{main}
Let $f\in\Z[T]$ be irreducible over $\Q$ of degree $d\ge3$. There are $c_f,\eta_f>0$ such that, for all sufficiently large $X$,
\begin{equation}\label{eq:main}
  \#\{X<n\le 2X:\ P^+(f(n))>X^{1+c_f}\}\ \ge\ \eta_f X .
\end{equation}
\end{theorem}

No condition is placed on the leading coefficient of $f$ or on its Galois group. In particular the theorem covers quartics with Galois group $A_4$ or $S_4$, and every fixed degree $d\ge5$. Taking $X=N/2$ gives $\max_{n\le N}P^+(f(n))\gg_f N^{1+c_f}$, which answers for these $f$ the question of Erd\H os whether the largest prime factor of $\prod_{n\le N}f(n)$ exceeds $N^{1+c}$ (see \href{https://old.renyi.hu/~p_erdos/1965-17.pdf\#page=23}{his 1965 paper, (45)}, and \href{https://www.erdosproblems.com/976}{Problem~976}). The stronger bound of order $N^d$ remains outside the scope of this paper. The exponent $c_f$ produced by the argument is extremely small and is not computed. The theorem says nothing about prime values of $f$.

\begin{center}
  \textbf{Lean 4 formalization of Theorem~\ref{main}}\\[2pt]
  \href{https://github.com/hxypqr/polynomial-prime-factors-lean4}{%
    \textcolor[HTML]{7030A0}{\textnormal{https://github.com/hxypqr/polynomial-prime-factors-lean4}}}\\[2pt]
  {\small The Lean proof takes four results from the literature as explicit hypotheses.}
\end{center}

\subsection*{Background}
Chebyshev showed that $P^+\big(\prod_{n\le N}(n^2+1)\big)/N\to\infty$, and Nagell extended this to general polynomials. Erd\H os~\cite{Erd52} obtained the lower bound $N(\log N)^{c\log\log\log N}$ for the largest prime factor of $\prod_{n\le N}f(n)$, and after work of Erd\H os and Schinzel, Tenenbaum~\cite[Th\'eor\`eme~2]{Ten} proved $N\exp((\log N)^{\alpha})$ for every $0<\alpha<2-\log 4$. A preprint maintained by Ranbaixin~\cite{Ran} reports the stronger bound $N^{1+(\log\log N)^{-1-\varepsilon}}$ for each fixed $\varepsilon>0$ and each irreducible $f$ of degree at least two. The gain in the exponent still tends to zero.

Hooley~\cite{Hoo67} showed $P^+(n^2+1)>n^{11/10}$ infinitely often. Deshouillers and Iwaniec~\cite{DI82} raised the exponent to $6/5$ using estimates for sums of Kloosterman sums, and Merikoski~\cite{Mer23} reached $1.279$. Runbo Li~\cite{Li} revisits the sieve integrals of Grimmelt and Merikoski~\cite{GM} and reports $P^+(n^2+1)>n^{1.317}$ for infinitely many $n$. Wu and Peng~\cite{WP} report $P^+(n^2+1)>n^{1.34571537}$ for a positive proportion of $n$ in every sufficiently large dyadic interval.

For $n^3+2$, Heath-Brown~\cite{HB} proved that a positive proportion of $n\in(X,2X]$ satisfy $P^+(n^3+2)>X^{1+10^{-303}}$, and Irving~\cite{Irv15} improved the exponent to $1+10^{-52}$. Ermoshin~\cite{Erm} extended Heath-Brown's theorem to all monic irreducible cubics, and Dartyge and Maynard~\cite{DM} to monic irreducible quartics with cyclic or dihedral Galois group.

\subsection*{From Erd\H os's balance to Heath-Brown's surplus}
All of these results descend from one principle, which goes back to Chebyshev and was developed by Erd\H os~\cite{Erd52}: compare the size of $\prod_{n}f(n)$ with what the small primes can contribute to it. The values $f(n)$, $n\le N$, have total logarithm about $dN\log N$. On the other hand the prime ideal theorem in $\Q(r)$, where $f(r)=0$, gives $\sum_{p\le z}\rho_f(p)(\log p)/p=\log z+O_f(1)$, where $\rho_f(p)$ counts roots modulo $p$. Hence primes up to $N$ supply only about $N\log N$, a fraction $1/d$ of the total, and the remainder must come from larger primes. Converting this deficit into a prime well beyond $N$ requires control of the primes just above $N$, that is, of how the roots of $f$ modulo $p$ sit relative to the interval of summation. For quadratics Hooley obtained this from Kloosterman sums; for higher degree no comparable equidistribution is known.

Heath-Brown~\cite[\S2, Lemma~2]{HB} reversed the direction of the argument. Weight each $n\in(X,2X]$ by
\[
  L(n)=\frac{1}{\log X}\sum_{p\le C_1X}v_p(f(n))\log p .
\]
The same prime ideal theorem shows that the mean of $L$ is $1+o(1)$. If a positive proportion of $n$ have $L(n)\ge1+\delta$, then another positive proportion must have $L(n)\le1-c$. For such $n$ the part of $|f(n)|\asymp X^d$ that is left unaccounted for has size about $X^{d-1+c}$ and lies on at most $d-1$ primes above $C_1X$; one of them exceeds $X^{1+c/(d-1)}$. Thus large primes never have to be examined directly. It suffices to \emph{manufacture} a surplus of small prime factors:
\begin{equation}\label{eq:goal}
  \text{for}\ \gg X\ \text{integers}\ n\in(X,2X]\ \text{find}\ M\mid f(n),\quad M\ge X^{1+\delta},\quad P^+(M)\le X.
\end{equation}
We take over this balance unchanged; it is Proposition~\ref{balance} below. The construction of $M$ is where the present work departs from its predecessors.

In~\cite{HB,Erm,DM} the divisor is a principal norm $M=\Nm(\alpha)$, with $\alpha$ in a box in the order $\OO=\Z[r]$. The element $\alpha$ determines a residue class $n_\alpha\bmod\Nm(\alpha)$ with $\Nm(\alpha)\mid f(n_\alpha)$. Because $\Nm(\alpha)>X$, the requirement $n_\alpha\in(X,2X]$ asks a residue to fall into a short interval of relative length $X/\Nm(\alpha)<1$. This cannot be counted class by class: for a single class one only has
\begin{equation}\label{rounding}
  \#\{X<n\le2X:\ n\equiv n_0\bmod M\}=\frac XM+O(1),
\end{equation}
and when $M>X$ the rounding errors exceed the main terms. What is needed is equidistribution of the fractions $n_\alpha/\Nm(\alpha)$ in $[0,1)$, hence cancellation in exponential sums over the family.

\subsection*{The short sum behind the norm-form method}
After reciprocity these exponential sums take the shape
\begin{equation}\label{eq:shortsum}
  \sum_{t\in I}\e_q\Big(\frac{c}{t-s}\Big),\qquad |I|\le H,
\end{equation}
where $\e_q(z)=\e(z/q)$, $\e(z)=e^{2\pi iz}$, and the quotient denotes multiplication by a modular inverse. The modulus $q$ is a value of an auxiliary form. In our notation (Lemma~\ref{pole} and \eqref{long}) $q$ divides the index form $Q(\bu)$, which is homogeneous of degree $D=\binom d2$, and $q\asymp H^D$; for quartics $D=6$. Thus \eqref{eq:shortsum} has length about $q^{1/D}$, which is $q^{1/6}$ for quartics. Completing the sum and applying the Weil--Estermann bound for Kloosterman sums gives $O(q^{1/2+o(1)})=O(H^{D/2+o(1)})$, larger than the trivial bound $H$ as soon as $D\ge3$.

Dartyge and Maynard~\cite{DM} overcame this in the cyclic and dihedral cases by choosing the parameters so that $q$ has a convenient factorization into prime factors of controlled size, and then applying a $q$-analogue of van der Corput's method in the spirit of Heath-Brown~\cite{HB78}, which differences along the factors of the modulus. The factorization of $q$ came from a factorization over $\Q$ of the auxiliary sextic form. Over a splitting field $Q$ is a product of linear forms indexed by the unordered pairs of roots (see \eqref{vand}). For $C_4$ and $D_4$ the six pairs fall into Galois orbits of sizes two and four, and the form factors over $\Q$. For $A_4$ and $S_4$ they form a single orbit, and the sextic is irreducible; the same happens whenever the Galois group acts transitively on unordered pairs, for instance for $S_d$ and $A_d$ when $d\ge4$. The factorization of values of an irreducible form of degree $D$ is out of reach, so the method stops. This is an obstruction to a construction, not evidence against the distribution being sought.

\subsection*{Auxiliary primes}
Requirement \eqref{eq:goal} does not ask $M$ to be a principal norm. We take
\begin{equation}\label{eq:Mintro}
  M=A(t)\,p_1p_2\cdots p_k,\qquad A(t)=\Nm(t-b_{\bu})\asymp H^d,\qquad p_i\asymp B_i=H^{1-e_i+o(1)},
\end{equation}
where $p_i$ runs through primes at which $f$ has a root $\theta_{p_i}$, the exponents $0<e_1<\dots<e_k$ are small and fixed, and $A(t)$ is a principal norm much smaller than $X$. The Chinese remainder theorem gives a unique class $n_0\bmod M$ with
\begin{equation}\label{eq:crtintro}
  n_0\equiv \frac{W(t)}{aQ}\ (\mathrm{mod}\ A(t)),\qquad n_0\equiv\theta_{p_i}\ (\mathrm{mod}\ p_i)\quad(1\le i\le k),
\end{equation}
and then $M\mid f(n_0)$ (Lemma~\ref{pole}). Every prime factor of $M$ is below $X$, while for $X\approx H^{d+k}$ the product exceeds $X^{1+\delta}$. In ideal-theoretic terms $M$ is the norm of $\fa=(t-b_{\bu})\fp_1\cdots\fp_k$, where $\fp_i$ is the prime of degree one above $p_i$ attached to the root $\theta_{p_i}$ (Remark~\ref{ideal}). Figure~\ref{fig:ideals} sets the two constructions side by side.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=3pt, align=center, inner sep=5pt, text width=5.8cm, font=\small},
  head/.style={font=\small\bfseries}]
\node[box, fill=gray!8] (L) at (0,0) {
  $\fa=(\alpha)$, \ $\alpha\in\OO$ in a box\\[2pt]
  $M=\Nm(\alpha)\asymp X^{1+\delta}$\\[2pt]
  $d$ coordinates of size $X^{(1+\delta)/d}$\\[2pt]
  after reciprocity: modulus $q$,\\ a value of the index form\\[2pt]
  cancellation needs a factorization of $q$};
\node[head, above=2pt of L] {Norm-form method \cite{HB,Erm,DM}};
\node[box, fill=blue!5] (R) at (8.4,0) {
  $\fa=(t-b_{\bu})\,\fp_1\cdots\fp_k$\\[2pt]
  $M=A(t)\,p_1\cdots p_k$\\[2pt]
  $A(t)\asymp H^{d}$, \ $p_i\asymp H^{1-e_i}$\\[2pt]
  one variable $t$ and $k$ free primes\\[2pt]
  same $q\mid Q(\bu)$, but $(p_i,q)=1$\\[2pt]
  cancellation from $k+1$ variables};
\node[head, above=2pt of R] {This paper};
\draw[-{Stealth[length=3mm]}, thick] (L.east) -- (R.west) node[midway, above=1pt, font=\scriptsize, align=center] {shrink the\\ principal\\ part};
\end{tikzpicture}
\caption{Two ways to build a divisor $M\mid f(n)$ with $M\ge X^{1+\delta}$ and $P^+(M)\le X$. Both are norms of ideals of $\OO$; only the shape of the ideal differs.}
\label{fig:ideals}
\end{figure}

Two features distinguish \eqref{eq:Mintro} from the construction in~\cite{DM}. The primes $p_i$ are not prime factors of the auxiliary modulus $q$; they are prime factors of $f(n_0)$, chosen freely. Moreover we insist on $(p_i,q)=1$, so the factorization of the index form never enters.

An obvious objection is that each prime adds a congruence. It adds roughly $B_i/\log H$ new choices and divides the chance of a hit by roughly $B_i$, so at the level of counting nothing is gained. The gain lies in the \emph{form} of the oscillation. Expanding the condition $n_0/M\in J$ in additive characters, applying the Chinese remainder theorem and reciprocity, one arrives (Section~\ref{sec:attach}) at sums of
\begin{equation}\label{eq:initialintro}
  w_0(t)\prod_{\ell=1}^k G_{\ell,p_\ell}\ \e_q\Big(\frac{a_1}{(t-s)\,p_1\cdots p_k}\Big).
\end{equation}
Here $w_0$ is a weight on $t$, the long phase is the sum \eqref{eq:shortsum} with $c$ divided by $p_1\cdots p_k$, and $G_{\ell,p_\ell}$ is a bounded function that sees $t$ and the other primes only modulo $p_\ell$; it contains the root $\theta_{p_\ell}$, about which nothing is known. Each auxiliary prime thus appears twice: as the period of a weight and as a factor of a modular denominator (Figure~\ref{fig:twolives}). The method uses these two appearances in a definite order.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  node distance=8mm and 6mm,
  blk/.style={draw, rounded corners=3pt, align=center, font=\small, inner sep=5pt},
  arr/.style={-{Stealth[length=2.6mm]}, thick}]
\node[blk, fill=gray!8] (top) {$\e(hn_0/M)$,\qquad $M=A(t)\,p_1\cdots p_k$};
\node[blk, below=10mm of top, fill=orange!8, text width=3.6cm] (mid) {modulo $C$:\\ a weight $w_0(t)$};
\node[blk, left=6mm of mid, fill=blue!6, text width=4.4cm] (left) {modulo $q\asymp H^D$:\\ $\e_q\Big(\dfrac{a_1}{(t-s)\,p_1\cdots p_k}\Big)$};
\node[blk, right=6mm of mid, fill=green!7, text width=4.4cm] (right) {modulo $p_i$:\ $G_{i,p_i}$,\\ a function of $t\bmod p_i$\\ and of $p_\ell\bmod p_i$};
\draw[arr] (top.south) -- (mid.north);
\draw[arr] (top.south) -- (left.north);
\draw[arr] (top.south) -- (right.north);
\node[font=\scriptsize, right=1mm of top.south east, anchor=north west] {CRT and reciprocity};
\node[blk, below=10mm of left, text width=4.4cm, fill=blue!3] (l2) {denominator $p_i$ absorbed\\ by $y-x=jb$ (difference)};
\node[blk, below=10mm of right, text width=4.4cm, fill=green!3] (r2) {weight removed by\\ Cauchy--Schwarz over $t\bmod p_i$};
\draw[arr] (left) -- (l2);
\draw[arr] (right) -- (r2);
\node[blk, fill=gray!8] (bot) at ($(l2.south)!0.5!(r2.south)+(0,-1.3)$) {one active prime fewer, one interval variable more};
\draw[arr] (r2.south) -- (bot.north east);
\draw[arr] (l2.south) -- (bot.north west);
\node[font=\scriptsize, align=center, below=2mm of bot] {order of use: periodicity, then positivity, then the difference};
\end{tikzpicture}
\caption{The two appearances of an auxiliary prime in the twisted sum \eqref{eq:initialintro}, and how each is disposed of.}
\label{fig:twolives}
\end{figure}

\subsection*{One auxiliary prime}
To see the mechanism, take $k=1$ and a model of \eqref{eq:initialintro}:
\begin{equation}\label{eq:model}
  S=\sum_{p\in\PP}\Big|\sum_{t\in I}w(t)\,G_p(t)\,\e_q\Big(\frac{c}{p\,(t-s)}\Big)\Big|,
\end{equation}
where $\PP$ is a set of primes in $[B,2B]$ coprime to $q$, $B=H^{1-e}$, $|w|\le1$, and $G_p$ is an arbitrary function of period $p$ bounded by one. Write $L_p(t)=w(t)\e_q(c/(p(t-s)))$.

\emph{Periodicity.} Grouping $t$ by its class modulo $p$ and applying Cauchy--Schwarz,
\[
  \Big|\sum_{t}G_p(t)L_p(t)\Big|^2\le\Big(\sum_{a\bmod p}\Big|\sum_{t\equiv a\,(p)}L_p(t)\Big|\Big)^2\le p\sum_{a\bmod p}\Big|\sum_{t\equiv a\,(p)}L_p(t)\Big|^2 .
\]
The unknown weight $G_p$, and with it the root $\theta_p$, has disappeared. The prime is still present, as the modulus of the classes and in the denominator of the phase.

\emph{Positivity.} Each class square is nonnegative, and after the first step it depends on $p$ only through $p$ itself, not through any property of $p$. Hence the sum over $p\in\PP$ may be enlarged to all integers:
\[
  \sum_{p\in\PP}\sum_{a\bmod p}\Big|\sum_{t\equiv a\,(p)}L_p(t)\Big|^2\ \le\ \sum_{\substack{B\le b\le2B\\(b,q)=1}}\ \sum_{a\bmod b}\Big|\sum_{t\equiv a\,(b)}L_b(t)\Big|^2 .
\]
The order of the operations matters. The weight must be removed before the relaxation, because it depends on $p$ through $\theta_p$, and the relaxation must precede the expansion of the square, which destroys positivity. If primality were kept, the next step would impose a prime-value condition on a difference of two integers.

\emph{The difference.} Expanding the square produces pairs $x\equiv y\bmod b$ in $I$. The $O(HB)$ diagonal pairs $x=y$ are counted trivially. Off the diagonal write $y-x=jb$ with $1\le|j|\le2H/B$; for fixed $j$ the pair $(x,y)$ determines $b$. The phase difference becomes
\begin{equation}\label{eq:bcancels}
  \frac cb\Big(\frac1{x-s}-\frac1{y-s}\Big)=\frac{c\,(y-x)}{b\,(x-s)(y-s)}=\frac{cj}{(x-s)(y-s)}\pmod q .
\end{equation}
The modulus $b$ has cancelled: a one-variable sum with a single pole has become a two-variable sum
\[
  \sum_{x,y\in I}u(x)v(y)\,\e_q\Big(\frac{cj}{(x-s)(y-s)}\Big),
\]
with fresh one-variable weights $u,v$. Altogether,
\begin{equation}\label{eq:onestepintro}
  \Big(\frac{S}{HB}\Big)^2\ \ll\ \frac BH\ +\ H^{o(1)}\,\frac HB\ \max_{j,u,v}\ \frac1{H^2}\Big|\sum_{x,y\in I}u(x)v(y)\,\e_q\Big(\frac{cj}{(x-s)(y-s)}\Big)\Big| .
\end{equation}

The new variable $y$ is tied to the old arithmetic data in a precise way, illustrated in Figure~\ref{fig:difference}. It lies in the same interval as $x$ and in the same class modulo $b=(y-x)/j$. Of the conditions originally imposed on $p$, that it be a prime at which $f$ has a root, with the chosen root $\theta_p$ entering the weight, nothing survives. What survives, that $b$ be an integer in $[B,2B]$ coprime to $q$ and divisible into $y-x$ with quotient $j$, is an indicator $K_j(y-x)$ of the difference alone. Lemma~\ref{separate} expands it in additive characters with coefficients of total size $H^{o(1)}$, and the characters are absorbed into $u$ and $v$. When more primes are present, $b$ also enters their weights, but only through its residue $(y-x)j^{-1}\bmod p_\ell$, which makes sense because $|j|<p_\ell$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.52cm,y=1cm]
\draw[thick] (-0.5,0) -- (24.5,0);
\foreach \i in {0,...,24} {\draw (\i,0.08) -- (\i,-0.08);}
\foreach \i in {2,6,10,14,18,22} {\fill[blue!70] (\i,0) circle (3.2pt);}
\node[below=3pt, font=\scriptsize] at (0,-0.08) {$\min I$};
\node[below=3pt, font=\scriptsize] at (24,-0.08) {$\max I$};
\node[above=4pt, font=\small] at (6,0.05) {$x$};
\node[above=4pt, font=\small] at (18,0.05) {$y$};
\draw[decorate, decoration={brace, amplitude=6pt, mirror}] (6,-0.45) -- (18,-0.45) node[midway, below=7pt, font=\small] {$y-x=jb$ \ ($j=3$)};
\draw[decorate, decoration={brace, amplitude=4pt}] (10,0.55) -- (14,0.55) node[midway, above=5pt, font=\small] {$b$};
\node[font=\small, align=left, anchor=west] at (25.3,0.1) {class $x\bmod b$\\ (blue)};
\node[font=\small, align=center] at (12,-1.75) {$\displaystyle \frac cb\Big(\frac1{x-s}-\frac1{y-s}\Big)=\frac{cj}{(x-s)(y-s)}\pmod q$,\qquad $b=\dfrac{y-x}{j}$ \ is determined by $(x,y,j)$};
\end{tikzpicture}
\caption{The exchange of a modulus for a variable. After Cauchy--Schwarz the auxiliary prime survives only as the common difference $b$ of a class in $I$; for fixed $j$ the integer $b$ is a function of the pair $(x,y)$ and disappears from the phase.}
\label{fig:difference}
\end{figure}

\subsection*{Iterating the exchange}
With $k$ auxiliary primes the same three operations can be repeated, each time with all earlier variables held fixed. For $k=3$ the phase evolves as follows:
\[
  \frac{c}{p_1p_2p_3(x_0-s)}\ \longrightarrow\ \frac{cj_1}{p_2p_3(x_0-s)(x_1-s)}\ \longrightarrow\ \frac{cj_1j_2}{p_3(x_0-s)(x_1-s)(x_2-s)}\ \longrightarrow\ \frac{cj_1j_2j_3}{\prod_{i=0}^3(x_i-s)} .
\]
At the $i$th exchange one differences in the newest variable only, so each earlier factor $x_m-s$ survives exactly once. The essential point is that the structure is closed: after each exchange the remaining local weights still depend only on residues modulo their own primes. For instance, after the first exchange $p_1$ has become $(x_1-x_0)/j_1$, and modulo $p_\ell$ with $\ell>1$ this is $(x_1-x_0)j_1^{-1}$, a function of $x_0,x_1\bmod p_\ell$. Proposition~\ref{exchange} proves this closure in general. Table~\ref{tab:stages} and Figure~\ref{fig:staircase} record the bookkeeping.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccccc@{}}
\toprule
stage $i$ & active primes & variables & numerator $a_i$ & diagonal & off-diagonal factor\\
\midrule
$1$ & $p_1,\dots,p_k$ & $x_0$ & $a_1$ & -- & -- \\
$2$ & $p_2,\dots,p_k$ & $x_0,x_1$ & $a_1j_1$ & $B_1/H$ & $H^{1+o(1)}/B_1$\\
$\vdots$ & $\vdots$ & $\vdots$ & $\vdots$ & $\vdots$ & $\vdots$\\
$i+1$ & $p_{i+1},\dots,p_k$ & $x_0,\dots,x_i$ & $a_1j_1\cdots j_i$ & $B_i/H$ & $H^{1+o(1)}/B_i$\\
$\vdots$ & $\vdots$ & $\vdots$ & $\vdots$ & $\vdots$ & $\vdots$\\
$k+1$ & none & $x_0,\dots,x_k$ & $a_1j_1\cdots j_k$ & $B_k/H$ & $H^{1+o(1)}/B_k$\\
\bottomrule
\end{tabular}
\medskip
\caption{One exchange consumes one auxiliary prime and creates one interval variable. The last two columns are the two terms in the one-step inequality \eqref{rec} that leads from stage $i$ to stage $i+1$.}
\label{tab:stages}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.7cm,y=0.62cm]
\foreach \s in {1,2,3,4} {
  \pgfmathtruncatemacro{\nv}{\s}
  \pgfmathtruncatemacro{\np}{4-\s}
  \foreach \v in {1,...,\nv} {\fill[blue!70] (\s,\v) circle (5pt);}
  \ifnum\np>0
   \foreach \p in {1,...,\np} {\fill[orange!80!black] ($(\s,\nv+\p)+(-0.06,-0.2)$) rectangle ++(0.12,0.4);}
  \fi
  \node[below, font=\small] at (\s,0.3) {$T_{\s}$};
}
\foreach \s/\t in {1/2,2/3,3/4} {
  \draw[-{Stealth[length=2.5mm]}, thick, gray] (\s+0.18,2.4) -- (\t-0.18,2.4);
}
\node[font=\scriptsize, above] at (1.5,2.5) {$p_1\to x_1$};
\node[font=\scriptsize, above] at (2.5,2.5) {$p_2\to x_2$};
\node[font=\scriptsize, above] at (3.5,2.5) {$p_3\to x_3$};
\fill[blue!70] (4.55,3.6) circle (5pt); \node[right, font=\small] at (4.62,3.6) {interval variable};
\fill[orange!80!black] (4.49,2.6) rectangle ++(0.12,0.4); \node[right, font=\small] at (4.62,2.8) {active prime};
\node[font=\small, align=left, anchor=west] at (4.48,1.4) {each arrow: periodicity,\\ positivity, difference,\\ Fourier separation};
\end{tikzpicture}
\caption{The iteration for $k=3$. The number of coupled primes, not the number of symbols, is the complexity that decreases. At stage $k+1$ only one-variable weights remain and Bourgain's theorem applies.}
\label{fig:staircase}
\end{figure}

\subsection*{Why many variables help}
At the last stage put $E=\{(x-s)^{-1}\bmod q:\ x\in I\}$. The terminal sum is essentially
\[
  \sum_{u_0,\dots,u_k\in E}\e_q(c'u_0u_1\cdots u_k),
\]
a multilinear sum over $k+1$ copies of a set of size about $q^{1/D}$. Each copy is far too small for any single-variable method, but Bourgain's sum--product theorem for arbitrary moduli~\cite{B08}, in the form \cite[Lemma~1]{BG}, gives a saving $q^{-\tau}$ once the number of factors is large enough, provided the sets do not concentrate on residue classes modulo large divisors of the modulus. Our sets satisfy this automatically. Inversion is a bijection on units and commutes with reduction, so for every $v\mid q$ and every class $a$,
\[
  \#\{x\in I:\ (x-s)^{-1}\equiv a\bmod v\}\le 1+\frac Hv .
\]
Lemma~\ref{terminal} deduces a saving $H^{-\zeta}$ for the weighted terminal sums. The divisor condition cannot be dropped: if $m=p^2$ and every set is $\{1+pt:0\le t\le\sqrt p\}$, all products lie in $1+p\Z$ and no cancellation occurs at frequency $1$.

\subsection*{Paying for the iteration}
Let $T_i$ be the normalized size of the sum at stage $i$ (see \eqref{Ti}). The exchange gives
\[
  T_i^2\ \ll\ \frac{B_i}H+H^{o(1)}\frac H{B_i}\,T_{i+1}.
\]
The first term comes from the diagonal, the second from the $O(H/B_i)$ values of $j$. Writing $B_i=H^{1-\theta_i}$,
\[
  T_i^2\ \ll\ H^{-\theta_i}+H^{\theta_i+o(1)}\,T_{i+1}.
\]
A small $\theta_i$ makes the diagonal useless, and a large $\theta_i$ makes the off-diagonal too expensive (Figure~\ref{fig:balance}). Equal exponents do not work: if every $\theta_i=\theta$ then even perfect terminal cancellation yields at best $T_k\ll H^{-\theta/2}$, and the next step reads $T_{k-1}^2\ll H^{-\theta}+H^{\theta/2}$, which is trivial. The saving at stage $i+1$ must pay for the loss at stage $i$; ignoring $H^{o(1)}$ this means $\theta_i<s_{i+1}$, where $T_{i+1}\ll H^{-s_{i+1}}$. Because $\theta_i$ may lie anywhere in $[e_i,2e_i]$ and the square root halves every saving, this forces $e_{i+1}>6e_i$. We choose the exponents backwards, starting from the terminal saving $\zeta$:
\[
  e_k<\zeta/32,\qquad e_{i}=e_{i+1}/32,\qquad \sigma=e_1/4.
\]
Then $T_i\ll H^{-e_i/3}$ by downward induction and $T_1\ll H^{-\sigma}$ (Proposition~\ref{elim}). The number $\sigma\approx\zeta\,32^{-k}$ is tiny, but any fixed positive saving suffices. Figure~\ref{fig:chain} shows the full chain of parameters.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=8.6cm, height=5.4cm,
  xmin=0, xmax=1, ymin=-1.05, ymax=0.45,
  axis lines=left,
  xlabel={$\theta_i=\log(H/B_i)/\log H$}, ylabel={exponent of $H$},
  xtick={0,0.5,1}, xticklabels={$0$,$s_{i+1}/2$,$s_{i+1}$},
  ytick={-1,-0.5,0}, yticklabels={$-s_{i+1}$,$-s_{i+1}/2$,$0$},
  legend style={font=\scriptsize, at={(1.02,1)}, anchor=north west, draw=none},
  every axis label/.style={font=\small}]
\addplot[blue, thick, domain=0:1] {-x};
\addlegendentry{diagonal $B_i/H$}
\addplot[orange!80!black, thick, domain=0:1] {x-1};
\addlegendentry{off-diagonal $(H/B_i)T_{i+1}$}
\addplot[black, very thick, dashed, domain=0:0.5] {-x};
\addplot[black, very thick, dashed, domain=0.5:1, forget plot] {x-1};
\addlegendentry{bound for $T_i^2$}
\addplot[only marks, mark=*, mark size=1.6pt] coordinates {(0.5,-0.5)};
\addplot[gray, densely dotted, forget plot] coordinates {(0,0) (1,0)};
\end{axis}
\end{tikzpicture}
\caption{The trade-off at one exchange when $T_{i+1}\ll H^{-s_{i+1}}$. The best single-step choice $\theta_i=s_{i+1}/2$ gives $T_i\ll H^{-s_{i+1}/4}$, so savings shrink geometrically as one moves back from the terminal stage.}
\label{fig:balance}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  n/.style={draw, rounded corners=2pt, font=\small, inner sep=4pt, align=center, fill=gray!6},
  arr/.style={-{Stealth[length=2.3mm]}, thick}]
\node[n] (D) {$D=\binom d2$};
\node[n, right=6mm of D] (g) {$\gamma=\frac1{4(D+1)}$};
\node[n, right=6mm of g, fill=blue!6] (B) {$\epsilon_0,\tau,r_*$\\ (Bourgain)};
\node[n, right=6mm of B] (kz) {$k=\max(2,r_*)$\\ $\zeta=\frac12\min(\nu,\tau,\frac1{10})$};
\node[n, below=9mm of kz] (ek) {$e_k<\min(10^{-3},\zeta/32)$};
\node[n, left=6mm of ek] (ei) {$e_{i}=e_{i+1}/32$};
\node[n, left=6mm of ei] (s) {$\sigma=e_1/4$};
\node[n, left=6mm of s] (del) {$\delta=\frac{\sigma}{20\Gamma}$,\\ $c_f=\frac{\xi\delta}{4(d-1)}$};
\draw[arr] (D) -- (g); \draw[arr] (g) -- (B); \draw[arr] (B) -- (kz); \draw[arr] (kz) -- (ek);
\draw[arr] (ek) -- (ei); \draw[arr] (ei) -- (s); \draw[arr] (s) -- (del);
\node[font=\scriptsize, above=1mm of B.north] {choice of parameters};
\draw[arr, gray, dashed] ($(del.south)+(0,-0.35)$) -- ($(ek.south)+(0,-0.35)$)
  node[midway, below, font=\scriptsize, black] {estimates applied: $T_{k+1}\to T_k\to\dots\to T_1\to$ discrepancy $\to$ \eqref{eq:goal}};
\end{tikzpicture}
\caption{All exponents are fixed in terms of $d$ before $X\to\infty$. They are chosen backwards from Bourgain's terminal saving, and the estimates are then applied in the opposite direction.}
\label{fig:chain}
\end{figure}

\subsection*{Relation with Nash's iteration}
The idea of introducing the primes $p_i$ deliberately, as new directions, was suggested to the author by Nash's work on isometric embeddings~\cite{Nash}. There one solves an underdetermined nonlinear system by enlarging the ambient space: the extra coordinates make the linearized problem solvable by pointwise algebra, the inversion loses derivatives, and Nash compensates the loss by smoothing, with parameters tuned from step to step; Moser~\cite{Moser} abstracted this into what is now called the Nash--Moser scheme. The present argument follows the same pattern at the level of strategy. One enlarges the family of divisors by free auxiliary primes; each new constraint is discharged by Cauchy--Schwarz, leaving only a denominator; a positive quadratic form allows the relaxation of primes to integers, in which the difference structure $b\mid y-x$ is available; and the scales $B_i$ play the part of the smoothing parameters, balancing a loss against a gain. The differences are equally definite. There is no inverse function theorem and no smoothing operator on a scale of spaces. The number of steps is a fixed $k$, not infinite, and every step costs a square root instead of producing quadratic convergence. Accordingly the parameters are chosen backwards from the terminal estimate and decrease geometrically. Section~\ref{sec:nash} gives a step-by-step comparison.

\subsection*{Twisting, number fields and relaxation}
The analytic input is a twist by additive characters, and it is natural to view it on the number-field side. A classical way to locate the mass of a residue class $u\bmod m$ is to probe a distribution by all characters at once: if $\mu_{s}$ gives mass proportional to $p^{-s}$ to primes $p\nmid m$, then
\[
  \mu_{s}(\{u\})=\frac1{\varphi(m)}\sum_{\chi\bmod m}\ol{\chi(u)}\,\frac{\sum_{p\nmid m}\chi(p)p^{-s}}{\sum_{p\nmid m}p^{-s}},
\]
and the nonvanishing of $L(1,\chi)$ makes every nonprincipal term vanish as $s\downarrow1$~\cite{Dir}. We use the additive analogue. The condition $n_0/M\in J$ is probed by $\e(hn_0/M)$, $1\le h\le H^\sigma$, and reconstructed by the Erd\H os--Tur\'an inequality~\cite{ET}; the rounding error \eqref{rounding} of each class is thereby converted into an oscillation that can cancel over the family.

The twist $\e(hn_0/M)$ is a function on $\OO/\fa$. The factorization $\fa=(t-b_{\bu})\fp_1\cdots\fp_k$ splits it, via the Chinese remainder theorem, into one factor for the principal part and one for each prime of degree one. The primes of degree one exist exactly at the rational primes where $f$ has a root, a set of positive density by the prime ideal theorem (Lemma~\ref{roots}). On the principal part, the identity $(T-s)W(T)=wA(T)$ modulo $q$ (Lemma~\ref{pole}) converts the congruence modulo $A(t)$ into the single reciprocal $1/(t-s)$ modulo $q$, and this is what makes the cancellation \eqref{eq:bcancels} possible. A generic difference of rational functions acquires a new numerator; the difference of two copies of $1/(t-s)$ has numerator exactly the separation of the arguments.

Twisting by characters, adding primes, and passing from primes to all integers enlarge the space in which the problem is posed. The point of each enlargement is that the larger space carries structure the original lacks: integers $b$ admit the parametrization $b=(y-x)/j$, while primes do not. The price is paid in the scales, and the optimization of Figure~\ref{fig:balance} shows exactly what can be afforded.

\subsection*{Higher dimensions and multilinear inequalities}
After $i$ exchanges the problem lives on $I^{i+1}$, a box of dimension $i+1$, while the modulus stays of size $H^{D}$. This shift of dimension has a precise meaning. The simplest bilinear bound for products of sets in $\Z/m\Z$ (see \eqref{bilinear}) is nontrivial only if the total number of variables exceeds $\log m/\log H\approx D$; this is a dimension count of the same type as the scaling condition in the Brascamp--Lieb inequalities~\cite{BL,BCCT}. The non-concentration hypothesis in Bourgain's theorem, which forbids too much mass on a coset of an ideal $v\Z/m\Z$, plays the part of the Brascamp--Lieb condition on subspaces. As the dimension grows the relevant exponents degrade in a controlled way. In the Loomis--Whitney inequality the exponent $1/(n-1)$ and the isoperimetric exponent $(n-1)/n$ move with $n$. In the arithmetic setting the threshold $\gamma=1/(4(D+1))$ shrinks as $d$ grows, the number $r_*(\gamma)$ of factors in Bourgain's theorem grows, and the final saving $\sigma\approx\zeta32^{-k}$ deteriorates. The relaxation step itself is the monotonicity of a quadratic form with a positive definite kernel, $\sum_b\one_{b\mid y-x}$, just as the heat content $\int_{E\times E}K_t(x-y)$ that encodes the isoperimetric inequality is a quadratic form with the positive definite heat kernel. Section~\ref{sec:dimension} states these comparisons precisely, together with the reasons they remain analogies: multiplication in $\Z/m\Z$ is not a linear projection, and Bourgain's oscillatory estimate is not deduced here from any rearrangement or Brascamp--Lieb inequality.

\subsection*{Limitations}
All constants depend on $f$ and are ineffective in practice: $\tau$ and $r_*$ in Bourgain's theorem are not explicit, and $\sigma$ is smaller than $\zeta$ by a factor $32^{k}$. Nothing is uniform in the degree. The method relies on two special features: the degree reduction $(T-s)W=wA$, which produces a reciprocal with a single pole, and the freedom to choose auxiliary primes of degree one. It yields a positive proportion with a prime just above $X$, and gives no information on the growth of order $X^{d-o(1)}$ conjectured for $P^+(f(n))$. The question raised by the method of~\cite{DM}, namely whether values of the quartic index form admit prescribed factorizations just beyond the volume range, remains open; the auxiliary primes here are expressly chosen coprime to that form. Finally, the hypothesis $d\ge3$ enters through $D=\binom d2\ge3$, which guarantees in Lemma~\ref{terminal} that the reduced modulus exceeds $H^2$; quadratic polynomials, for which $D=1$, lie outside the method and are treated by different tools~\cite{Hoo67,DI82,Mer23}.

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:mass} gives Heath-Brown's reduction in the normalization used here. Sections~\ref{sec:norm} and~\ref{sec:supply} construct the principal part of the divisor and the reciprocal identity behind \eqref{eq:bcancels}. Section~\ref{sec:attach} attaches the auxiliary primes and computes the twisted sums. Section~\ref{sec:twice} carries out the first two exchanges explicitly, and Section~\ref{sec:iterate} isolates the invariant class of sums and proves the one-step inequality. Section~\ref{sec:bourg} applies Bourgain's theorem and fixes the scales. Section~\ref{sec:count} converts cancellation into an excess of divisors, controls multiplicities and proves Theorem~\ref{main}. Section~\ref{sec:analogies} compares the argument with Nash's iteration and with multilinear and isoperimetric inequalities; nothing in it is used in the proof.

Throughout, $\e(z)=e^{2\pi iz}$ and $\e_m(z)=\e(z/m)$. Inside $\e_m$ a quotient means multiplication by the inverse of the denominator modulo $m$; inside $\e$ it is an ordinary real quotient. Terms with zero weight are omitted before any inversion. Sums over real intervals run over their integer points. Implied constants in $\ll$, $O(\cdot)$ and $\asymp$ may depend on $f$ and on all parameters fixed in terms of $f$, which are chosen before $X\to\infty$.

\medskip\noindent\textbf{Acknowledgements.}
The author thanks the members of the Zeta Dream QQ group for many helpful discussions over a long period.

\medskip\noindent\textbf{AI Statement.}
The author first discussed this problem with OpenAI's GPT-6.3 Astra while revisiting earlier attempts to generalize Dirichlet's theorem. The ideas the author brought to these discussions were quite abstract. The author proposed building up the desired estimate in small steps, relaxing the constraints in the spirit of Nash's iteration, reducing the complexity at each step, and optimizing the parameters at the end. The author also suggested looking for a role for Brascamp--Lieb-type identities and for arithmetic or algebraic rigidity. The motivation for this approach is discussed in the opening sections of~\cite{HJ26} and~\cite{Hu26}.

The author did not know how to implement this strategy for polynomial values. At the author's request, GPT-6.3 Astra developed most of the technical argument. The author was genuinely surprised that the model could give these abstract ideas such a concrete arithmetic form.

Claude Opus 5.5 and Gemini 4 NEON helped turn the argument into detailed working notes for the author to study. The first draft laid out the steps of the proof, but the calculations obscured the ideas that made the argument work. The author therefore rewrote the proof to bring out those ideas and explain the motivation for each step. The author decided how to organize the manuscript and what to include in each section. For example, the exposition works through the first two exchanges of a prime for a summation variable before presenting the general iteration.

Claude Opus 5.5 and Gemini 4 NEON drafted most of the English prose. The author reviewed each draft, revising some passages directly and asking the models to rework others.

The author has checked the proof as a whole and understands the motivation for each step and the mathematical insights behind it. The author has not yet fully understood every detail of the longer calculations and takes responsibility for the contents of the paper.

\section{Heath-Brown's reduction}\label{sec:mass}

This section reduces Theorem~\ref{main} to the construction \eqref{eq:goal}. The argument is Heath-Brown's \cite[\S2, Lemma~2]{HB}; see also \cite[Lemma~3.1]{DM}. We give it in the normalization needed later, because the deduction uses information beyond a first moment.

Choose $C_1>1$ such that $|f(n)|<(C_1X)^d$ on $(X,2X]$ for large $X$. Give the integers of this interval the uniform probability and define
\begin{equation}\label{mass}
 S_X(n)=\prod_{p\le X}p^{v_p(f(n))},\qquad
 L(n)=\frac1{\log X}\sum_{p\le C_1 X}v_p(f(n))\log p .
\end{equation}
The larger cut-off in $L$ ensures that at most $d-1$ prime factors of $f(n)$, counted with multiplicity, remain outside it; the smaller cut-off in $S_X$ is the one convenient for constructing divisors.

The only arithmetic input is the average behaviour of the root counts. We state it for the fixed field generated by a root of $f$, since uniformity will later be needed over a family of polynomials that all define this field.

\begin{lemma}\label{roots}
For $f$ as in Theorem~\ref{main} let $\rho_f(m)$ be the number of roots of $f$ modulo $m$. Then
\begin{align}
 \sum_{p\le z}\frac{\rho_f(p)\log p}{p}&=\log z+O_f(1),&
 \sum_{p\le z}\frac{\rho_f(p)}{p}&=\log\log z+O_f(1),\label{primeavg}\\
 \sum_{p\le z}\rho_f(p)&\sim \Li(z),&
 \rho_f(p^j)&\ll_f 1\quad(j\ge1).\label{primeavg2}
\end{align}
\end{lemma}

\begin{proof}
Change the sign of $f$ if necessary, let $a>0$ be its leading coefficient, and set
\begin{equation}\label{monic}
 F(T)=a^{d-1}f(T/a),\qquad F(r)=0,\qquad K=\Q(r),\qquad \OO=\Z[r].
\end{equation}
Then $F$ is monic, integral and irreducible, and $\rho_f(p)=\rho_F(p)$ for $p\nmid a$. Away from the discriminant of $F$ the roots of $F$ modulo $p$ correspond to the prime ideals of $K$ of degree one above $p$. The prime ideal theorem for the fixed field $K$, with its classical error term (see e.g.~\cite{LO}), gives $\sum_{p\le z}\rho_F(p)\log p=z+O_f(z\exp(-c\sqrt{\log z}))$ for some $c>0$; prime ideals of higher residue degree contribute $O_f(\sqrt z\log z)$ to the weighted count of ideals of norm at most $z$, which is absorbed. Partial summation gives the assertions about primes; compare the proof of \cite[Proposition~3]{BR}. An error term of this quality, or a Mertens-type estimate, is needed because a bare asymptotic would not give the bounded remainders in \eqref{primeavg}.

For prime powers, choose $U,V\in\Z[T]$ with $Uf+Vf'=D_0\in\Z\setminus\{0\}$, which is possible by separability. At $p\nmid D_0$ every root lifts uniquely. For each of the finitely many remaining primes let $v=v_p(D_0)$. If $j>2v+1$, every root $x\bmod p^j$ has $v_p(f'(x))\le v$. If a second root $y$ agrees with $x$ modulo $p^{v+1}$, then
\[
 f(y)-f(x)=(y-x)\big(f'(x)+(y-x)R_{x,y}\big),\qquad R_{x,y}\in\Z ,
\]
and the bracket has valuation at most $v$, so $y\equiv x\bmod p^{j-v}$. Hence at most $p^v$ roots lie above each of the $p^{v+1}$ classes, and $\rho_f(p^j)\le p^{2v+1}$; for $j\le 2v+1$ the same bound is trivial.
\end{proof}

\begin{proposition}\label{balance}
One has $\EE L=1+O_f(1/\log X)$. Suppose that for some fixed $\delta,\xi>0$ and every sufficiently large $X$,
\begin{equation}\label{target}
  \Prob\{S_X(n)\ge X^{1+\delta}\}\ge\xi .
\end{equation}
Then Theorem~\ref{main} holds with $c_f=\xi\delta/(4(d-1))$ and $\eta_f=\xi\delta/4$.
\end{proposition}

\begin{proof}
For $p\le C_1X$ and $j\log p\le d\log(C_1X)$ we have
\[
 \#\{X<n\le 2X:\ p^j\mid f(n)\}=X\rho_f(p^j)/p^j+O(\rho_f(p^j)),
\]
and $p^j\nmid f(n)$ for larger $j$. Summing against $\log p$, each prime contributes $O_f(\log X)$ in rounding errors by Lemma~\ref{roots}, so all primes contribute $O_f(X)$. Among the main terms, those with $j\ge2$ contribute $O_f\big(X\sum_p(\log p)/p^2\big)=O_f(X)$, and those with $j=1$ contribute $X\log X+O_f(X)$ by \eqref{primeavg}. Dividing by $(X+O(1))\log X$ gives $\EE L=1+O_f(1/\log X)$.

If $L$ were identically one this mean would carry no information; hypothesis \eqref{target} puts a positive amount of mass \emph{above} one, since $L(n)\ge\log S_X(n)/\log X$. Writing $u_+=\max(u,0)$,
\begin{equation}\label{deficit}
 \EE(1-L)_+=\EE(L-1)_++1-\EE L\ \ge\ \xi\delta-o(1).
\end{equation}
Since $0\le(1-L)_+\le1$, the event $L\le1-\xi\delta/2$ has probability at least $\xi\delta/2-o(1)$. On this event the product of the prime powers $p^{v_p(f(n))}$ with $p>C_1X$ equals
\[
 |f(n)|\,X^{-L(n)}\ \ge\ X^{d-1+\xi\delta/2+o(1)}
\]
uniformly, because $|f(n)|\asymp_f X^d$. As $|f(n)|<(C_1X)^d$, there are at most $d-1$ such prime factors with multiplicity, and the largest exceeds $X^{1+c_f}$ for large $X$.
\end{proof}

\begin{remark}
The proposition is an instance of an indirect principle familiar from Erd\H os's work: a statistic with a known mean controls a property of a set without any independence. In Erd\H os's proof that every finite set $E$ of nonzero integers contains a sum-free subset of size at least $|E|/3$~\cite[Theorem~2]{Erd}, one keeps $a\in E$ when $\{\theta a\}\in(1/3,2/3)$ for a uniform $\theta\in\R/\Z$; each $a$ survives with probability $1/3$, so some $\theta$ keeps a third of $E$. Here, however, the mean alone is useless: \eqref{deficit} needs a quantitative deviation on one side before it can force one on the other. The rest of the paper constructs that deviation.
\end{remark}

\section{Norm divisors and a single reciprocal}\label{sec:norm}

The identity $\Nm_{K/\Q}(an-r)=F(an)=a^{d-1}f(n)$ suggests looking for divisors of $f(n)$ among norms of elements of the order $\OO$ of \eqref{monic}. A single element $t-b$ provides both a divisor, through its norm, and a test for divisibility, through the quotient ring. We need this test to reduce to \emph{one ordinary integer congruence}, and we need a simple expression for that congruence when the roles of the two moduli are exchanged by reciprocity. Related constructions appear in \cite[\S\S5.2--5.3]{DM}.

Use the basis $1,r,\ldots,r^{d-1}$ of $\OO$ throughout. For $\bu=(u_1,\ldots,u_{d-1})\in\Z^{d-1}$ put
\[
 b=b_{\bu}=\sum_{j=1}^{d-1}u_jr^j,\qquad
 A(T)=\Nm_{K/\Q}(T-b)=T^d+A_{d-1}T^{d-1}+\cdots,\qquad D=\binom d2 .
\]
With columns written in the basis above, take the determinants
\begin{equation}\label{dets}
 Q=Q(\bu)=\det[1,b,\ldots,b^{d-1}],\qquad
 w=w(\bu)=\det[1,b,\ldots,b^{d-2},r].
\end{equation}
Thus $Q$ is the index form. Let $W_j$ be the determinant obtained from that of $Q$ by replacing the column $b^j$ by $r$. Cramer's rule gives
\begin{equation}\label{adj}
 W(T)=\sum_{j=0}^{d-1}W_jT^j,\qquad W(b)=Qr,\qquad W_{d-1}=w .
\end{equation}
By homogeneity $W_j$ has degree $D-j$ in $\bu$ when it is nonzero, so $W(t)\ll_f H^D$ for $|\bu|,|t|\ll_f H$.

\begin{lemma}\label{pole}
Suppose $Q>0$, $A=A(t)>0$ and $(A,aQ)=1$. Then
\begin{equation}\label{cong}
 an-r\in(t-b)\OO \quad\Longleftrightarrow\quad
 n\equiv W(t)/(aQ)\pmod A ,
\end{equation}
and every $n$ in this class satisfies $A\mid f(n)$. Moreover, for every $q\mid Q$ with $(w,q)=1$, put $s\equiv W_{d-2}/w-A_{d-1}\pmod q$. Then
\begin{equation}\label{poleid}
 (T-s)W(T)=wA(T)\quad\text{in }(\Z/q\Z)[T] .
\end{equation}
In particular, if $(A(t),q)=1$ then $(t-s,q)=1$ and $W(t)/A(t)\equiv w/(t-s)\pmod q$.
\end{lemma}

\begin{proof}
Multiplication by $t-b$ on $\OO$ has determinant $A$, so $\OO/(t-b)\OO$ has $A$ elements. In the quotient the image of $b$ is $t$, and $Q$ is invertible, so by \eqref{adj} the image of $r$ is the image of the rational integer $W(t)Q^{-1}$. Since $r$ generates $\OO$, the map $\Z\to\OO/(t-b)\OO$ is onto, and its kernel is $A\Z$. This proves \eqref{cong}. Taking norms and using $F(an)=a^{d-1}f(n)$ and $(a,A)=1$ gives $A\mid f(n)$.

Modulo $q$ the full basis $1,b,\dots,b^{d-1}$ is singular, but its first $d-1$ vectors can be completed by $r$, because $w$ is a unit. Consider $P(T)=(T-s)W(T)-wA(T)$. Its coefficient of $T^d$ is $W_{d-1}-w=0$, and its coefficient of $T^{d-1}$ is $W_{d-2}-sw-wA_{d-1}\equiv0\bmod q$. Hence $P$ has degree at most $d-2$ modulo $q$. Also $P(b)=(b-s)Qr-wA(b)\equiv0$ in $\OO/q\OO$, by \eqref{adj} and the Cayley--Hamilton theorem $A(b)=0$. As $1,b,\dots,b^{d-2}$ are independent over $\Z/q\Z$, every coefficient of $P$ vanishes modulo $q$. At $T=t$ the right side of \eqref{poleid} is a unit, so both factors on the left are units. The argument works over $\Z/q\Z$ for any $q$, including prime powers.
\end{proof}

\para{An example at a prime power}
Take $f(T)=T^3-2$, so $r^3=2$, and $b=3r+r^2$. Then $b^2=12+2r+9r^2$, so $Q=25$ and $w=-1$. One finds
\[
 A(T)=T^3-18T-58,\qquad W(T)=12+9T-T^2,\qquad s\equiv-9\bmod25 .
\]
Indeed $W(b)=25r$ and $(T+9)W(T)+A(T)=25(3T+2)$. At $t=10$ we get $A=762$ and $W(10)=2$; the class $n\equiv2/25\equiv122\bmod762$ satisfies $122^3-2=762\cdot2383$. In the opposite direction $W(10)/A(10)\equiv-1/19\bmod25$, as \eqref{poleid} predicts.

\begin{remark}\label{ideal}
Lemma~\ref{pole} and the auxiliary primes of Section~\ref{sec:attach} have a common ideal-theoretic description. Let $p\nmid aA(t)$ be a prime and $\theta$ a root of $f$ modulo $p$. Then $\fp=(p,\,r-a\theta)\OO$ satisfies $\OO/\fp\cong\Z[T]/(F,p,T-a\theta)\cong\F_p$, because $F(a\theta)=a^{d-1}f(\theta)\equiv0\bmod p$, and $an-r\in\fp$ if and only if $n\equiv\theta\bmod p$. Ideals of coprime norms are comaximal, so for distinct such primes $p_1,\dots,p_k$ the ideal $\fa=(t-b)\fp_1\cdots\fp_k$ is the intersection of its factors, $\OO/\fa\cong\Z/M\Z$ with $M=A(t)p_1\cdots p_k$, and $an-r\in\fa$ exactly for $n$ in the class \eqref{eq:crtintro}. Every prime dividing $A(t)$ also has a prime of degree one above it, since $\OO/(t-b)\OO\cong\Z/A\Z$. Thus $M$ is the norm of an ideal all of whose prime factors have degree one; the norm-form method uses principal ideals of this kind, and the present construction allows a small principal factor times free primes of degree one.
\end{remark}

The degree reduction in \eqref{poleid} has a specific purpose. A generic difference of two rational functions acquires a new polynomial numerator. The difference of two copies of $1/(t-s)$ has as numerator exactly the separation of the two arguments, and in Section~\ref{sec:twice} this separation will absorb a modulus. For the identity to be available we need $(q,w)=1$ for a large divisor $q$ of $Q$; the next lemma shows that $Q$ and $w$ have no common factor as polynomials.

\begin{lemma}\label{resultant}
As a polynomial in $u_1$, $Q$ is monic of degree $D$, and its resultant with $w$,
\[
 R(u_2,\ldots,u_{d-1})=\Res_{u_1}(Q,w),
\]
is a nonzero integer polynomial.
\end{lemma}

\begin{proof}
Let $r_1,\ldots,r_d$ be the roots of $F$ and $b_\ell=\sum_j u_jr_\ell^j$. Dividing the Vandermonde determinant in the $b_\ell$ by that in the $r_\ell$ gives
\begin{equation}\label{vand}
 Q=\prod_{\ell<m}\frac{b_m-b_\ell}{r_m-r_\ell}.
\end{equation}
Each factor is a linear form with $u_1$-coefficient one. Its $u_2$-coefficient is the pair sum $r_\ell+r_m$, and for $d\ge4$ its $u_3$-coefficient is $(r_\ell+r_m)^2-r_\ell r_m$. For $d=3$ the three pair sums are distinct, and for $d\ge4$ the pair sum and pair product determine the unordered pair. Hence the $D$ hyperplanes are distinct.

At a generic point of one of these hyperplanes exactly two of the $b_\ell$ coincide. In embedding coordinates the vectors $1,b,\ldots,b^{d-2}$ then span the hyperplane on which those two coordinates agree, by the Vandermonde determinant in the $d-1$ distinct values, and $r$ lies outside it. Hence no factor of $Q$ divides $w$, and since every factor involves $u_1$, the resultant is nonzero.
\end{proof}

The coincidence of two conjugates thus serves twice: it describes the linear factors of the index form, and it explains why the replacement column $r$ survives their vanishing. The factorization \eqref{vand} also shows that $Q$ is irreducible over $\Q$ whenever the Galois group of $F$ acts transitively on unordered pairs of roots, which is the obstruction described in the introduction.

\section{A supply of principal norms}\label{sec:supply}

We now choose the vectors $\bu$ and the values $t$ that will carry the principal part of the divisor. Fix a product of open bounded boxes $\mathcal U\times\mathcal I$ of positive side lengths around $(1,0,\ldots,0,T_0)$, where $T_0>2+2\max_\ell |r_\ell|$. Shrink them so that $|\mathcal I|\le1$, the first coordinate on $\mathcal U$ lies in $(0.9,1.1)$, and for $\bu\in H\mathcal U$, $t\in I=H\mathcal I$,
\begin{equation}\label{shape}
 Q\asymp H^D,\qquad |t-b_\ell|\asymp H\ \ (1\le\ell\le d),\qquad
 A_*H^d\le A(t)\le1.05\,A_*H^d
\end{equation}
for some $A_*>0$, with $Q>0$. This is possible by continuity and homogeneity, since at the centre the normalized index form equals one. The control of \emph{every} conjugate in \eqref{shape} will later bound the number of generators of one ideal.

\begin{proposition}\label{supply}
There are fixed $C\in\Z_{\ge1}$ and $0<\kappa<1/4$ such that for all sufficiently large $H$ there are $\gg_f H^{d-1}$ integer vectors $\bu\in H\mathcal U$ with
\begin{equation}\label{goodvec}
 aQ=Cq,\qquad q\mid Q,\qquad(q,Cw)=1,\qquad q\asymp H^D .
\end{equation}
For each such vector there is a set $\TT_{\bu}\subset I\cap\Z$ of size $\gg_f H/\log H$ on which
\begin{equation}\label{goodt}
 (A(t),aQ)=1\qquad\text{and}\qquad p\mid A(t)\ \Longrightarrow\ p>H^\kappa .
\end{equation}
\end{proposition}

The coprimality conditions are those needed in Lemma~\ref{pole}. The lower bound for the prime factors of $A(t)$ serves a different purpose: an integer of size $O_f(X^d)$ has only boundedly many prime factors above a fixed power of $X$, and this will allow us to count divisors without losing a factor that grows with $X$.

\begin{proof}
\para{A fixed exceptional part}
Take $P_0>2d$ so large that every prime divisor of $a$, of the discriminant of $F$, and of the content of $R$ is at most $P_0$. Put $L_0=\prod_{p\le P_0}p$ and require
\[
 \bu\equiv(L_0,0,\ldots,0)\pmod{L_0^2},\qquad t\equiv1\pmod{L_0}.
\]
By homogeneity $Q=L_0^Dq$ with $q\equiv Q(1,0,\dots,0)=1\bmod L_0$, so $(q,L_0)=1$. Also $b\equiv0\bmod L_0\OO$, whence $A(T)\equiv T^d$ and $A(t)\equiv1\bmod L_0$. Take $C=aL_0^D$.

\para{Common divisors of $q$ and $w$}
For $P_0<p\le H^{1/2}$ a common zero of $Q$ and $w$ modulo $p$ forces $R(\bu')\equiv0\bmod p$, where $\bu'=(u_2,\ldots,u_{d-1})$. This leaves $O_f(p^{d-3})$ choices of $\bu'\bmod p$ and, by monicity, at most $D$ choices of $u_1$ for each. Since every coordinate progression has $\gg_f H/L_0^2>p$ points once $H$ is large, the excluded proportion is $O_f(p^{-2})$ with an implied constant independent of $P_0$. Enlarging $P_0$ if necessary, these proportions sum to less than $1/4$.

For $p>H^{1/2}$, first discard the $O_f(H^{d-2})$ vectors with $R(\bu')=0$. Otherwise $0<|R(\bu')|\ll_f H^{O_f(1)}$ has $O_f(1)$ prime divisors this large, and each excludes $O_f(1+H^{1/2})$ values of $u_1$, a vanishing proportion in total. We may also require
\begin{equation}\label{harmq}
 \sum_{p\mid q}\frac1p\ll_f1 .
\end{equation}
Indeed, for $P_0<p\le H^{1/2}$ monicity bounds the mean contribution of $p$ by $O_f(p^{-2})$; prime divisors above $H^{1/2}$ contribute $O_f(H^{-1/2})$ per vector, since $q\asymp H^D$. Markov's inequality with a large threshold leaves a positive proportion of the progression after all exclusions.

\para{The sieve has dimension one}
Fix a surviving vector. For $p>P_0$ the polynomial $A$ is monic of degree $d$, so $\rho_A(p)\le d$. If moreover $p\nmid q$, the vectors $1,b,\dots,b^{d-1}$ form a basis modulo $p$, and $T\mapsto b$ induces
\[
 \F_p[T]/(A)\ \simeq\ \OO/p\OO\ \simeq\ \F_p[T]/(F).
\]
Counting homomorphisms to $\F_p$ gives $\rho_A(p)=\rho_F(p)$. We may therefore use \eqref{primeavg} for the single polynomial $F$ although $A$ varies. The exceptional primes $p\mid q$ change the logarithm of the sieve product by $O_f(\sum_{p\mid q}1/p)=O_f(1)$, by \eqref{harmq}. Hence
\begin{equation}\label{sieveprod}
 V(z)=\prod_{P_0<p\le z}(1-g(p))\asymp_f(\log z)^{-1},
 \qquad g(p)=\rho_A(p)/p ,
\end{equation}
uniformly in the surviving vectors.

\para{A lower sieve with controlled remainder}
For squarefree $m$ composed of primes in $(P_0,z]$ the Chinese remainder theorem gives
\begin{equation}\label{trial}
 \#\{t\in I\cap\Z:\ t\equiv1\bmod L_0,\ m\mid A(t)\}
 =Y\prod_{p\mid m}g(p)+O(d^{\omega(m)}),\qquad
 Y=|I|_{\R}/L_0 ,
\end{equation}
where $|I|_{\R}$ is the real length and $\omega(m)$ the number of prime factors of $m$. Rounding errors must be paid only at small moduli, so we truncate as follows. Split the sieving primes into blocks $z^{2^{-j-1}}<p\le z^{2^{-j}}$, $j\ge0$, discarding empty blocks. Let $I_j$ be the indicator that no prime of block $j$ divides $A(t)$. For a fixed positive integer $J_0$, truncate inclusion--exclusion in the indicators $\one_{p\mid A(t)}$ after $2(J_0+j)$ and $2(J_0+j)+1$ primes, obtaining $U_j$ and $L_j$. Bonferroni's inequalities give $0\le I_j\le U_j$ and $I_j\ge L_j$. Telescoping the difference of products and enlarging the undifferenced factors to $U_i$ gives
\begin{equation}\label{bon}
 \prod_j I_j\ge\prod_j U_j-\sum_j(U_j-L_j)\prod_{i\ne j}U_i .
\end{equation}

To evaluate the main terms coming from \eqref{trial}, introduce independent Bernoulli variables with probabilities $g(p)$ and write $\EE_0$ for expectation in this model; it is only a device for evaluating a polynomial term by term and asserts nothing about the actual $t$. Mertens' estimate and $g(p)\le d/p$ bound the sum of the probabilities in each block by a constant $M_f$. Since $g(p)<1/2$,
\[
 \EE_0U_j\ge\prod_{p\text{ in block }j}(1-g(p))\ge e^{-2M_f},\qquad
 \EE_0(U_j-L_j)\le \frac{M_f^{\,2(J_0+j)+1}}{(2(J_0+j)+1)!}.
\]
Choose $J_0$ with $\sum_j\EE_0(U_j-L_j)/\EE_0U_j<1/2$. Independence across blocks then gives at least $V(z)/2$ for the model expectation of the right side of \eqref{bon}.

Every modulus that occurs is at most $z^{B_{\rm sv}}$, where
\[
 B_{\rm sv}=\sum_{j\ge0}(2(J_0+j)+1)2^{-j}=4J_0+6 ,
\]
and it occurs at most once in each product of block polynomials. Choose $z=H^\kappa$ with $0<\kappa<1/4$ and $\kappa B_{\rm sv}<1/3$. There are $O(1+\log\log H)$ nonempty blocks, so the total remainder is
\[
 \ll_f (1+\log\log H)\sum_{m\le H^{1/3}}d^{\omega(m)}
 \ll_f H^{1/3+o(1)} .
\]
By \eqref{sieveprod} at least $\gg_f H/\log H$ points survive. Finally the $O_{f,\kappa}(1)$ primes $p>z$ dividing $q$ each exclude $O_f(1+H/z)$ further points by the root bound, which is $o_f(H/\log H)$ in total. This proves \eqref{goodt}.
\end{proof}

\section{Auxiliary primes and the twisted sum}\label{sec:attach}

\subsection{The family of divisors}
Fix $\bu$ as in Proposition~\ref{supply}. The parameters below will be fixed in Section~\ref{sec:bourg} in terms of $D$ alone. Take an integer $k\ge2$ and small positive exponents satisfying
\begin{equation}\label{scales}
 e_{i+1}=32e_i\ (1\le i<k),\qquad e_k<10^{-3},\qquad
 \sigma=e_1/4,\qquad H^{1-2e_i}\le B_i\le H^{1-e_i}.
\end{equation}
For large $H$ the intervals $[B_i,2B_i]$ are disjoint, with $B_1$ the largest. Let $\lambda=1/(100k)$ and $J_i=[B_i,(1+\lambda)B_i)$. Let $\PP_i$ be the set of primes $p\in J_i$ with $p\nmid Cq$ at which $f$ has a root, and for each such $p$ fix once and for all a root $\theta_p$. By Lemma~\ref{roots},
\begin{equation}\label{plen}
 \sum_{p\in J_i}\rho_F(p)\sim\frac{\lambda B_i}{\log B_i},
 \qquad |\PP_i|\gg_f B_i/\log H ,
\end{equation}
because $\rho_F(p)\le d$, $\rho_F$ and $\rho_f$ agree away from $a$, and $Cq$ has only $O_f(1)$ prime factors of this size.

For $\bp=(p_1,\ldots,p_k)\in\prod_i\PP_i$ put
\[
 B=\prod_{i=1}^k p_i,\qquad V_0=\prod_{i=1}^k B_i,\qquad M=A(t)B.
\]
Call $(t,\bp)$ admissible if $t\in\TT_{\bu}$ and $(A(t),B)=1$. The unique $0\le n_0<M$ with
\begin{equation}\label{crt}
 n_0\equiv\frac{W(t)}{aQ}\pmod{A(t)},\qquad
 n_0\equiv\theta_{p_i}\pmod{p_i}\quad(1\le i\le k)
\end{equation}
satisfies $M\mid f(n_0)$ by Lemma~\ref{pole}. For fixed $t\in\TT_{\bu}$ only $O_f(1)$ primes of each range divide $A(t)\asymp H^d$, so the number $\mathcal A_{\bu}$ of admissible pairs satisfies
\begin{equation}\label{population}
 \mathcal A_{\bu}\gg_f HV_0/(\log H)^{k+1}.
\end{equation}

\subsection{The twisted sum}
For an integer $1\le h\le H^\sigma$ we compute $\e(hn_0/M)$; in this subsection $A=A(t)$. The Chinese remainder theorem gives
\begin{equation}\label{crtexp}
 \e(hn_0/M)=
 \e_A\Big(\frac{hW(t)}{aQB}\Big)
 \prod_{i=1}^k\e_{p_i}\Big(\frac{h\theta_{p_i}}{A\,(B/p_i)}\Big).
\end{equation}
For coprime positive integers $u,v$ reciprocity of inverses gives $\e_u(z/v)=\e(z/(uv))\,\e_v(-z/u)$, since $v\ol v+u\ol u\equiv1\bmod uv$ with the inverses taken modulo $u$ and $v$ respectively. Apply this with $u=A$ and $v=aQB=CqB$; all inverses exist for admissible pairs. The real factor satisfies
\[
 \e\Big(\frac{hW(t)}{aQAB}\Big)=1+O_f(H^{\sigma-d})
\]
by \eqref{shape} and \eqref{adj}, and replacing it by $1$ costs $O_f(H^{1+\sigma-d}V_0)$ in the whole sum over admissible pairs. The remaining factor $\e_{CqB}(-hW(t)/A)$ splits over the coprime moduli $q$, $C$ and $p_1,\dots,p_k$.

\para{The long modulus}
By \eqref{poleid} the factor modulo $q$ is
\begin{equation}\label{long}
 \e_q\Big(\frac{-hW(t)}{ACB}\Big)
 =\e_q\Big(\frac{-hw}{CB(t-s)}\Big)
 =\e_q\Big(\frac{a_1}{(t-s)p_1\cdots p_k}\Big),
 \qquad a_1\equiv-hw/C\pmod q .
\end{equation}
In particular $(a_1,q)=(h,q)\le H^\sigma$. The variable $t$ ranges over an interval of length at most $H$, while $q\asymp H^D$: for a quartic the length is at most of order $q^{1/6}$. As with a very short Weyl sum, any bound that treats the interval as a full period swamps the cancellation being sought; here the phase is a modular reciprocal rather than a polynomial.

\para{The fixed modulus}
The factor $\e_C(-hW(t)/(AqB))$ is interpreted as $1$ when $C=1$. Split each $\PP_i$ according to the residue of its elements modulo $C$; there are at most $C^k$ parts. Within one part this factor depends on $t$ alone, and multiplied by $\one\{t\in\TT_{\bu}\}$ it becomes a weight $w_0(t)$, extended by zero, supported on $(t-s,q)=1$ and independent of the prime tuple.

\para{The individual prime moduli}
For $p=p_i$, combining the factor from reciprocity with the $p$-term of \eqref{crtexp} gives exactly
\begin{equation}\label{local}
 G_{i,p}=\one_{p\nmid A(t)}\,\e_p\Big(
 \frac{h\big(\theta_p-W(t)/(Cq)\big)}
 {A(t)\prod_{\ell\ne i}p_\ell}\Big).
\end{equation}
We set it equal to zero whenever a denominator is not a unit. This convention distributes the joint condition $(A(t),B)=1$ over the individual primes, and it defines a bounded function even on residues that do not occur. The function may depend in any way on its own prime, including through the root $\theta_p$, but it sees $t$ and the other primes only modulo $p$.

Combining the three pieces, the sum over admissible pairs in one part becomes the sum over $t\in I$ and $\bp$ of
\begin{equation}\label{initial}
 w_0(t)\prod_{\ell=1}^k G_{\ell,p_\ell}\
 \e_q\Big(\frac{a_1}{(t-s)\prod_{\ell=1}^k p_\ell}\Big).
\end{equation}
The prime that introduced the unknown local factor \eqref{local} also appears, to the first power, in the denominator of \eqref{long}. The two appearances are used in a fixed order: periodicity disposes of the local factor, and only afterwards is the denominator exchanged for an interval variable.

\section{Trading a prime for a variable}\label{sec:twice}

This section carries out the first two exchanges explicitly; Section~\ref{sec:iterate} abstracts the structure that makes the process repeatable. Write $R_\ell=\prod_{m>\ell}p_m$ and $V_\ell=\prod_{m>\ell}B_m$, empty products being one, and write $\bp_{>i}$ for the primes still present after step $i$. Below, $b$ denotes a positive integer that replaces a prime inside a square; the algebraic element $b_{\bu}$ is fixed and plays no further role. Every new interval variable runs over the same set $I\cap\Z$.

\subsection{First exchange: from one pole to two}
Put $x=x_0=t$. For fixed $\bp_{>1}$ remove $G_{1,p_1}$ from \eqref{initial} and call the rest $L_{p_1}(x)$. For \emph{every} integer $B_1\le b\le2B_1$ with $(b,q)=1$ define
\begin{equation}\label{Lb1}
 L_b(x)=w_0(x)\prod_{\ell>1} G_{\ell,p_\ell}(x;b,\bp_{>1})\
 \e_q\Big(\frac{a_1}{bR_1(x-s)}\Big),
\end{equation}
where in $G_{\ell,p_\ell}$ the slot formerly occupied by $p_1$ receives $b\bmod p_\ell$. (A factor's own prime is omitted from its list of other primes.) No root $\theta_b$ appears in \eqref{Lb1}.

Consider
\[
 S_1=\sum_{\bp}\abs{\sum_{x\in I}G_{1,p_1}L_{p_1}(x)} .
\]
For fixed primes $G_{1,p_1}$ is constant on classes $x\bmod p_1$. Split the inner sum by these classes, apply the triangle inequality, and then Cauchy--Schwarz over $(\bp_{>1},p_1,x\bmod p_1)$, which has $O(V_1B_1^2)$ indices. This gives
\begin{equation}\label{sq1}
 \frac{S_1^2}{(HB_1V_1)^2}\ll
 \frac1{H^2V_1}
 \sum_{\bp_{>1}}\sum_{\substack{B_1\le b\le2B_1\\(b,q)=1}}
 \sum_{c\bmod b}\abs{\sum_{\substack{x\in I\\x\equiv c\bmod b}}L_b(x)}^2 .
\end{equation}
Two different inequalities have been used. The bound $|G_{1,p_1}|\le1$ was applied only after the class was fixed. The sum over primes $p_1\in\PP_1$ was then enlarged to the displayed integers because each \emph{whole square} is nonnegative; enlarging after expansion would have no justification.

Expand the square. The two points $x,y\in I$ satisfy $b\mid y-x$. The $O(HB_1V_1)$ diagonal terms contribute $O(B_1/H)$ to \eqref{sq1}. For the others write
\[
 y-x=j_1 b,\qquad 1\le |j_1|\le2H/B_1 .
\]
For fixed signed $j_1$ the ordered pair determines $b$. In $\Z/q\Z$ the phase of $L_b(x)\ol{L_b(y)}$ has argument
\begin{equation}\label{diff1}
 \frac{a_1}{bR_1}\Big(\frac1{x-s}-\frac1{y-s}\Big)
 =\frac{a_1j_1}{R_1(x-s)(y-s)} .
\end{equation}
Only $b$, $R_1$, $x-s$ and $y-s$ have been inverted; $j_1$ need not be a unit modulo $q$.

\para{The remaining local weights}
For $\ell>1$ we have $|j_1|\le2H^{2e_1}<p_\ell$. In the ring modulo $p_\ell$ put $d_{1,\ell}=(y-x)j_1^{-1}$. The new local factor is
\begin{equation}\label{firstG}
 G^{(2)}_{\ell,p_\ell}(x,y;\bp_{>1})=
 G_{\ell,p_\ell}(x;d_{1,\ell},\bp_{>1})\,
 \ol{G_{\ell,p_\ell}(y;d_{1,\ell},\bp_{>1})}.
\end{equation}
Apart from its unrestricted dependence on $p_\ell$, it depends only on $x$, $y$ and the other remaining primes modulo $p_\ell$. In particular, for $\ell=2$ the whole expression \eqref{firstG} is constant on classes $y\bmod p_2$ once $x$ is fixed, which is what the next exchange requires.

\subsection{The range and the gcd condition}\label{sec:separate}
After \eqref{diff1} the pairs $(x,y)$ are still constrained by the requirement that $b=(y-x)/j_1$ be an integer in $[B_1,2B_1]$ coprime to $q$. This constraint depends only on the difference and can be separated into one-variable characters at negligible cost. We record this once, since it is used before every subsequent square.

\begin{lemma}\label{separate}
Let $q,B\ge1$, $H\ge2$ and $j\ne0$ be integers, and for $\Delta\in\Z$ put
\begin{equation}\label{cut}
 K_{j}(\Delta)=
 \one_{\Delta\in j[B,2B]}
 \sum_{v\mid q}\mu(v)\one_{|j|v\mid\Delta},
\end{equation}
where $j[B,2B]$ is the image of $[B,2B]$ under multiplication by $j$. Then $K_j(\Delta)=1$ if $\Delta/j$ is an integer in $[B,2B]$ coprime to $q$, and $K_j(\Delta)=0$ otherwise. Moreover there are finitely many real numbers $\alpha$ and complex numbers $c_\alpha$ such that
\begin{equation}\label{lone}
 K_{j}(y-x)=\sum_{\alpha}c_\alpha\,\e(-\alpha x)\e(\alpha y)\quad(x,y\in\Z,\ |y-x|\le H),
 \qquad
 \sum_\alpha |c_\alpha|\ll \tau(q)\log(2H) ,
\end{equation}
where $\tau$ is the divisor function and the implied constant is absolute.
\end{lemma}

\begin{proof}
If $j\nmid\Delta$ every term of the sum vanishes. If $\Delta=jb$, then $|j|v\mid\Delta$ if and only if $v\mid b$, even when $(v,j)>1$, and the sum over $v$ is $\one_{(b,q)=1}$. (Replacing $|j|v$ by a least common multiple would in general give the wrong condition.) This proves the first assertion.

Intersect $j[B,2B]$ with $[-H,H]$ and regard its integer points as a set $E$ of consecutive residues modulo an integer $N\in[3H,4H+2]$; no two integers of $[-H,H]$ are identified. Finite Fourier inversion gives $\one_E(\Delta)=\sum_{r\bmod N}c_r\e_N(r\Delta)$ with $c_r=N^{-1}\sum_{u\in E}\e_N(-ru)$, and summing geometric series, $|c_0|\le1$ and $|c_r|\ll1/\min(r,N-r)$ for $0<r<N$, so $\sum_r|c_r|\ll\log(2H)$. Also $\one_{m\mid\Delta}=m^{-1}\sum_{l\bmod m}\e_m(l\Delta)$, an expansion with coefficients of total size one, for any $m=|j|v$. Multiplying the two expansions and summing over the $\tau(q)$ divisors $v$ gives \eqref{lone}, since $\e(\alpha(y-x))=\e(-\alpha x)\e(\alpha y)$.
\end{proof}

Since $\tau(q)=H^{o(1)}$, the cost of separation is $H^{o(1)}$. The coefficients do not depend on the remaining primes. The substituted local factors \eqref{firstG} are defined on the full product of residues and agree with the original weights on the support of $K_{j_1}$; this is why one first multiplies by the exact indicator and only then expands it. An individual Fourier term need not respect the original range.

For fixed $j_1$ and a single Fourier term, absorb the characters into the weights $u(x)=w_0(x)\e(-\alpha x)$ and $v(y)=\ol{w_0(y)}\e(\alpha y)$. The summand becomes
\begin{equation}\label{stage2}
 u(x)v(y)\prod_{\ell>1}G^{(2)}_{\ell,p_\ell}(x,y;\bp_{>1})\
 \e_q\Big(\frac{a_2}{(x-s)(y-s)p_2R_2}\Big),\qquad a_2=a_1j_1 .
\end{equation}
The variables now run over a Cartesian product with separate one-variable weights, although they remain coupled through the surviving local factors and the phase. The price paid so far is $H^{o(1)}$ for each of the $O(H/B_1)$ values of $j_1$, in a bound for a \emph{square}.

\subsection{Second exchange: why the first prime does not return}
Take one expression \eqref{stage2}, with $j_1$ and the Fourier term fixed, and let $S_2$ be the sum over $\bp_{>1}$ of the absolute value of its double sum over $x,y\in I$. Separate $G^{(2)}_{2,p_2}$; for fixed $x$ and fixed primes it is constant on classes $y\bmod p_2$, including both occurrences of $d_{1,2}$. Apply the triangle inequality in $x$ and in that class. The first Cauchy--Schwarz factor is now $O(HV_2B_2^2)$. For the second, put
\[
 L^{(2)}_b(x,y)=u(x)v(y)
 \prod_{\ell>2}G^{(2)}_{\ell,p_\ell}(x,y;b,\bp_{>2})\
 \e_q\Big(\frac{a_2}{(x-s)(y-s)bR_2}\Big),
\]
where $b$ replaces $p_2$, including in both copies in \eqref{firstG}. Nonnegativity of the class squares again allows all $B_2\le b\le2B_2$ coprime to $q$, and
\begin{equation}\label{sq2}
 \frac{S_2^2}{(H^2B_2V_2)^2}\ll
 \frac1{H^3V_2}\sum_{\bp_{>2}}\sum_{x\in I}
 \sum_{\substack{B_2\le b\le2B_2\\(b,q)=1}}
 \sum_{c\bmod b}\abs{\sum_{\substack{y\in I\\y\equiv c\bmod b}}
 L^{(2)}_b(x,y)}^2 .
\end{equation}
Expanding produces $y,z\in I$. The diagonal $z=y$ has $O(H^2B_2V_2)$ terms and contributes $O(B_2/H)$. Off the diagonal put $z-y=j_2b$ with $1\le |j_2|\le2H/B_2$; the phase becomes
\begin{equation}\label{diff2}
 \frac{a_2}{(x-s)bR_2}\Big(\frac1{y-s}-\frac1{z-s}\Big)
 =\frac{a_1j_1j_2}{(x-s)(y-s)(z-s)R_2} \pmod q .
\end{equation}
The factor $x-s$ survives \emph{once}, because the difference is taken with $x$ fixed. The outer weights become $|u(x)|^2v(y)\ol{v(z)}$.

It is instructive to open one surviving local factor. For $\ell>2$ define, modulo $p_\ell$,
\[
 d_{2,\ell}=(z-y)j_2^{-1},\qquad
 d_{1,\ell}^{\,y}=(y-x)j_1^{-1},\qquad
 d_{1,\ell}^{\,z}=(z-x)j_1^{-1};
\]
both inverses exist by \eqref{scales}. Writing $G(t;d_1,d_2)$ for $G_{\ell,p_\ell}$ with its first two prime slots filled as indicated and the other prime residues suppressed, the new factor is
\begin{equation}\label{secondG}
 G^{(3)}_{\ell,p_\ell}
   =G(x;d_{1,\ell}^{\,y},d_{2,\ell})\,
        \ol{G(y;d_{1,\ell}^{\,y},d_{2,\ell})}\,
    \ol{G(x;d_{1,\ell}^{\,z},d_{2,\ell})}\,
        G(z;d_{1,\ell}^{\,z},d_{2,\ell}).
\end{equation}
The two former first-prime slots generally carry \emph{different} residues. Requiring them to agree would impose a spurious constraint: by the time we square in $y$, the first $b$ has been summed out and the first restriction separated, so nothing asks for a common integer in those slots. If $k=2$ there are no surviving factors.

Finally $K_{j_2}(z-y)$ is separated by Lemma~\ref{separate}, at cost $H^{o(1)}$ for each of the $O(H/B_2)$ values of $j_2$. Its characters multiply $v(y)$ and $\ol{v(z)}$ and leave $|u(x)|^2$ unchanged. For each coefficient the entire sum over $x,y,z$ is kept inside one absolute value, and only then are the bounds summed over $\bp_{>2}$. In particular the temporary triangle inequality in $x$ before \eqref{sq2} does not leave separate absolute values for different $x$ after the expansion. This is why the next step has the same form as the previous one.

\para{The example continued}
In the example of Section~\ref{sec:norm}, $8^3\equiv2\bmod17$ and $7^3\equiv2\bmod11$. Appending these conditions to $122\bmod762$ gives $n_0\equiv93848\bmod142494$. To illustrate the modular identities alone, take $a_1=1$, $p_1=17$, $p_2=11$ and the points $x=10$, $y=95$, $z=117$, so that $y-x=5\cdot17$ and $z-y=2\cdot11$. With $s\equiv-9\bmod 25$ the first difference is
\[
 \frac1{17\cdot11\cdot19}-\frac1{17\cdot11\cdot104}
 \equiv17-12\equiv5\equiv\frac{5}{11\cdot19\cdot104}\pmod{25},
\]
in accordance with \eqref{diff1}. The second, with the factor $19=x-s$ held fixed, is
\[
 \frac5{11\cdot19\cdot104}-\frac5{11\cdot19\cdot126}
 \equiv5-20\equiv10\equiv\frac{10}{19\cdot104\cdot126}\pmod{25},
\]
as in \eqref{diff2}. Here $j_1=5$ is not a unit modulo $25$ but is invertible modulo $11$, exactly where \eqref{firstG} needs its inverse. Also $(z-x)/5$ is not an integer, which illustrates why divisibility must not be imposed term by term after the first Fourier expansion. The example concerns only the algebraic identities and makes no claim about the sieve, scale or terminal hypotheses.

\section{The invariant class and the one-step inequality}\label{sec:iterate}

We now formalize the calculation of Section~\ref{sec:twice}. The aim is a class of sums, indexed by the stage $i$, that is mapped into the class of stage $i+1$ by one exchange. For this analytic part $D\ge3$ is any integer, $q\asymp H^D$, $s$ is any residue modulo $q$, $I$ is any interval of length at most $H$, and each $\PP_i$ may be \emph{any} set of primes in $[B_i,2B_i]$ coprime to $q$; the full sets of Section~\ref{sec:attach} and their parts modulo $C$ are allowed.

At stage $i$, $1\le i\le k+1$, write $\bx=(x_0,\ldots,x_{i-1})\in I^i$ and $\bp=(p_i,\ldots,p_k)$. For each $\ell\ge i$ admit an arbitrary function $G_{\ell,p_\ell}$, bounded by one, of the residues
\begin{equation}\label{slots}
 \big(\bx\bmod p_\ell,\ (p_m\bmod p_\ell)_{i\le m\le k,\ m\ne\ell}\big).
\end{equation}
It may depend freely on its own prime $p_\ell$, but all dependence on the other active primes must pass through the displayed residues. Each weight $w_j(x_j)$ is bounded by one, supported on $(x_j-s,q)=1$, and independent of the active primes. Put
\begin{align}
 F_i(\bx,\bp)&=\prod_{j<i}w_j(x_j)\prod_{\ell=i}^kG_{\ell,p_\ell}\
 \e_q\Big(\frac{a_i}{\prod_{j<i}(x_j-s)\prod_{\ell=i}^k p_\ell}\Big),
 \label{Fi}\\
 a_i&=a_1\prod_{\ell=1}^{i-1}j_\ell,\qquad
 (a_1,q)\le H^\sigma,\qquad 1\le|j_\ell|\le2H/B_\ell .\label{freq}
\end{align}
The fixed earlier choices may enter the functions in \eqref{slots}. Since $(ab,q)\le(a,q)(b,q)$, the frequency satisfies
\begin{equation}\label{gcd}
 (a_i,q)\le 2^k H^{\sigma+2\sum_{\ell=1}^k e_\ell}\le H^{1/2}
\end{equation}
for large $H$, by \eqref{scales} and $\sum_\ell e_\ell\le(32/31)e_k$. This bound replaces any requirement that the $j_\ell$ be units modulo $q$. For fixed $q,s,I,B_\ell,\PP_\ell$ define
\begin{equation}\label{Ti}
 T_i=\sup\ \frac{1}{H^i\prod_{\ell=i}^k B_\ell}
      \sum_{\bp}\abs{\sum_{\bx\in I^i}F_i(\bx,\bp)} ,
\end{equation}
the supremum being over all admissible weights, local functions and frequencies at stage $i$. At $i=k+1$ the outer sum has a single term. The number of coupled prime factors in \eqref{slots} is $k+1-i$; this integer, and not the number of symbols in the weights, is the complexity that decreases.

\begin{proposition}\label{exchange}
Assume \eqref{scales} and the conventions \eqref{slots}--\eqref{Ti}. For $1\le i\le k$,
\begin{equation}\label{rec}
 T_i^2\ll \frac{B_i}{H}+H^{o(1)}\frac H{B_i}\,T_{i+1}.
\end{equation}
\end{proposition}

\begin{proof}
Write $\bx=(\bz,x)$ with $i-1$ old variables $\bz$, put $p=p_i$ and $\bp'=\bp_{>i}$, and factor $F_i=G_{i,p}L_p$. Let $S_i$ be the sum in \eqref{Ti} before normalization. For fixed $\bz$ the factor $G_{i,p}$ is constant on classes $x\bmod p$. The triangle inequality in $\bz$ and in these classes, followed by Cauchy--Schwarz over $(\bp',p,\bz,x\bmod p)$ and enlargement of the nonnegative class squares from $p\in\PP_i$ to integers $b$, gives
\begin{equation}\label{gensquare}
 S_i^2\ll H^{i-1}V_iB_i^2
 \sum_{\bp',\bz}\ \sum_{\substack{B_i\le b\le2B_i\\(b,q)=1}}\
 \sum_{c\bmod b}\abs{\sum_{\substack{x\in I\\x\equiv c\bmod b}}L_b(\bz,x;\bp')}^2 ,
\end{equation}
where $b$ is substituted through its residues modulo the other primes and its inverse modulo $q$. The prefactor counts the outer indices. Dividing by $(H^iB_iV_i)^2$ leaves the factor $1/(H^{i+1}V_i)$, and the diagonal contributes $O(H^iV_iB_i)$ terms, hence $O(B_i/H)$.

On the remaining pairs put $y-x=jb$ with $1\le |j|\le2H/B_i$. As in \eqref{diff1}, the shared reciprocal factors stay in place and $a_{i+1}=a_ij$. The old weights become $|w_m(z_m)|^2$, and the last two become $w_{i-1}(x)$ and $\ol{w_{i-1}(y)}$. In every surviving local factor substitute $b\equiv(y-x)j^{-1}\bmod p_\ell$, which is possible since $|j|<p_\ell$ for $\ell>i$; multiplication by the conjugate copy preserves the form \eqref{slots}. Now separate $K_j(y-x)$ by Lemma~\ref{separate} before any further square. For a single coefficient $c_\alpha$, the unnormalized contribution is at most
\[
 |c_\alpha|\sum_{\bp'}\abs{\sum_{\bz,x,y}
 F_{i+1}((\bz,x,y),\bp')}\ \le\ |c_\alpha|\,H^{i+1}V_i\,T_{i+1} ,
\]
because the characters and the coefficients do not depend on $\bp'$. Summing over $\alpha$ and then over the signed $j$ gives \eqref{rec}, uniformly in the data, so the supremum may be taken.
\end{proof}

\section{Terminal cancellation and the backward choice of scales}\label{sec:bourg}

When the last auxiliary prime has been removed, the sum has $k+1$ independent variables and its weight is a product of one-variable functions. We choose $k$ large enough to apply the following theorem of Bourgain.

\begin{theorem}[Bourgain]\label{Bourgain}
For every $\gamma>0$ there are $\epsilon_0,\tau>0$ and $r_*\in\Z_{>0}$ with the following property. Let $m$ be a positive integer and let $E_1,\dots,E_{r_*}\subset\Z/m\Z$ satisfy $|E_i|>m^\gamma$. Suppose that for each $i$, every divisor $v\mid m$ with $v>m^{\epsilon_0}$ and every class $a\bmod v$,
\begin{equation}\label{nc}
 \#\{u\in E_i:\ u\equiv a\bmod v\}<v^{-\gamma}|E_i|.
\end{equation}
Then, for every $\xi$ with $(\xi,m)=1$,
\begin{equation}\label{Bdest}
 \abs{\sum_{u_1\in E_1,\ldots,u_{r_*}\in E_{r_*}}
             \e_m(\xi u_1\cdots u_{r_*})}
 \ll m^{-\tau}\prod_{i=1}^{r_*}|E_i| .
\end{equation}
\end{theorem}

This is \cite[Lemma~1]{BG}, where it is derived from Bourgain's sum--product theorem in $\Z/m\Z$ for arbitrary $m$~\cite{B08}; see also~\cite{B07}. The index $r_*$ is unrelated to the algebraic number $r$. Decreasing $\epsilon_0$ only strengthens the hypothesis, so we may assume $\epsilon_0<1/2$.

The divisor condition matters even when all elements are units. If $m=p^2$ and every $E_i=\{1+pt:\ 0\le t\le\lfloor\sqrt p\rfloor\}$, then any product of a fixed number of elements is $1+p\sum t_i\bmod p^2$, and at frequency $1$ the phases tend uniformly to $1$ as $p$ grows. All elements lie above one class modulo $p$, and a large Cartesian product alone provides no saving.

\begin{lemma}\label{terminal}
For each integer $D\ge3$ there are $k\ge2$ and $\zeta>0$, depending only on $D$, such that the following holds. Suppose $q\asymp H^D$, $(a',q)\le H^{1/2}$, $s$ is any residue modulo $q$, and $I$ is an interval of length at most $H$. Then for arbitrary $|w_i|\le1$ supported on integers $x\in I$ with $(x-s,q)=1$,
\begin{equation}\label{weighted}
 \abs{\sum_{x_0,\ldots,x_k\in I}\ \prod_{i=0}^k w_i(x_i)\
 \e_q\Big(\frac{a'}{\prod_{i=0}^k(x_i-s)}\Big)}
 \ll H^{k+1-\zeta}.
\end{equation}
\end{lemma}

\begin{proof}
Apply Theorem~\ref{Bourgain} with $\gamma=1/(4(D+1))$, and put
\[
 k=\max(2,r_*),\qquad
 0<\nu<\min(1/4,\epsilon_0/2),\qquad
 \zeta=\tfrac12\min(\nu,\tau,1/10).
\]
First remove the common factor of frequency and modulus: with $g=(a',q)$ and $m=q/g$ we have $H^2<m<H^{D+1}$ for large $H$, and the phase becomes $\e_m$ with the unit frequency $a'/g$. Freeze all but $r_*$ variables. Their reciprocal factors are units modulo $m$ and can be absorbed into the frequency; this is why the bound \eqref{gcd} for $(a_i,q)$ suffices.

Decompose each unfrozen weight into the positive and negative parts of its real and imaginary parts, and write $u=\int_0^1\one_{u>t}\dd t$ for $0\le u\le1$. Up to a constant depending on $r_*$, it suffices to bound sums over arbitrary subsets $S_i$ of the supports. If some $S_i$ has fewer than $H^{1-\nu}$ elements, the trivial bound, including the frozen variables, is $O_k(H^{k+1-\nu})$. This case cannot be avoided, since an arbitrary weight may isolate a tiny set.

Otherwise, for each $S=S_i$ the map $x\mapsto(x-s)^{-1}\bmod m$ is injective on $S$ because $m>H$, and its image $E$ has at least $H^{1-\nu}>m^\gamma$ elements. Above any class modulo a divisor $v\mid m$ there are at most $1+H/v$ preimages: a nonunit class has none, and a unit class imposes a single congruence on $x$, since inversion commutes with reduction. Hence the proportion of $E$ above a class is at most
\[
 \begin{cases}
  2H^\nu/v,&m^{\epsilon_0}<v\le H,\\
  2H^{\nu-1},&v>H .
 \end{cases}
\]
In the first range $v^{1-\gamma}>H^{2\epsilon_0(1-\gamma)}>2H^\nu$ for large $H$; in the second $v^{-\gamma}\ge m^{-\gamma}>H^{-1/4}>2H^{\nu-1}$. Thus \eqref{nc} holds, with strict inequality, for every set arising from the decomposition.

Theorem~\ref{Bourgain} gives a factor $m^{-\tau}\le H^{-2\tau}$ in this case. Summing over the $O_k(H^{k+1-r_*})$ frozen choices and integrating over the level sets, and combining with the small-set case, gives \eqref{weighted}.
\end{proof}

\subsection{Working backwards from the saving}
The estimates so far explain why one should add primes; each removal, however, has a cost. Put $\theta_i=\log(H/B_i)/\log H$, so that $e_i\le\theta_i\le2e_i$ by \eqref{scales}. If $T_{i+1}\ll H^{-\lambda'}$, then \eqref{rec} reads
\begin{equation}\label{balancecost}
 T_i^2\ll H^{-\theta_i}+H^{-(\lambda'-\theta_i)+o(1)} .
\end{equation}
A smaller $B_i$ suppresses the diagonal but increases the number of signed differences, and at a single step the two exponents balance at $\theta_i=\lambda'/2$, before the square root is taken (Figure~\ref{fig:balance}). Equal exponents cannot be propagated: even with excellent terminal cancellation the diagonal at the last exchange certifies at most $\theta_k/2$, which is smaller than the loss at the preceding step if $\theta_{k-1}=\theta_k$. The exponents must therefore increase towards the terminal stage.

\begin{proposition}\label{elim}
Let $k,\zeta$ be as in Lemma~\ref{terminal}, assume \eqref{scales}, and require
\begin{equation}\label{smallest}
 0<e_k<\min(10^{-3},\zeta/32).
\end{equation}
Then $T_1\ll H^{-\sigma}$. In particular, restrictions on the first variable, such as the roughness condition \eqref{goodt} on $A(t)$, may be arbitrary one-variable weights.
\end{proposition}

\begin{proof}
By \eqref{gcd} and Lemma~\ref{terminal}, $T_{k+1}\ll H^{-\zeta}$. At $i=k$ the two terms of \eqref{rec} are $\ll H^{-e_k}$ and $\ll H^{2e_k-\zeta+o(1)}\le H^{-30e_k+o(1)}$. For $i<k$ assume $T_{i+1}\ll H^{-e_{i+1}/3}$. Then
\[
 T_i^2\ll H^{-e_i}+H^{2e_i-e_{i+1}/3+o(1)}
       =H^{-e_i}+H^{-(26/3)e_i+o(1)} .
\]
In either case the square root leaves a saving of at least $e_i/3$ for large $H$. Downward induction gives $T_1\ll H^{-e_1/3}\ll H^{-\sigma}$.
\end{proof}

The margin is generous, so that every $B_i$ in the range \eqref{scales} is allowed; the factor $32$ is sufficient and not optimal. The number of steps is fixed first, the admissible losses are chosen backwards, and the estimates are then applied forwards. No limit in $k$ is taken.

\section{From cancellation to an excess of divisors}\label{sec:count}

\subsection{A discrepancy bound uniform in the vector}

\begin{proposition}\label{disc}
Let $D=\binom d2$, choose the parameters as in Proposition~\ref{elim}, fix a vector $\bu$ from Proposition~\ref{supply} and prime ranges as in Section~\ref{sec:attach}. For every interval $J\subset[0,1)$,
\begin{equation}\label{discbound}
 \#\{(t,\bp)\ \text{admissible}:\ n_0/M\in J\}
 =|J|\,\mathcal A_{\bu}+O_f\big(H^{1-\sigma}V_0\log(2H)\big),
\end{equation}
with $\mathcal A_{\bu}$ as in \eqref{population}.
\end{proposition}

\begin{proof}
Let $S(h)=\sum\e(hn_0/M)$, summed over admissible pairs. By \eqref{crtexp}--\eqref{initial}, each of the $C^k$ parts modulo $C$ is a sum of the type defining $T_1$, with $(a_1,q)\le h$, and the triangle inequality over the primes yields exactly the placement of absolute values in \eqref{Ti}. Hence, uniformly for $1\le h\le H^\sigma$,
\[
 |S(h)|\ll_f HV_0T_1+H^{1+\sigma-d}V_0
       \ll_f H^{1-\sigma}V_0 .
\]
With $K_0=\lfloor H^\sigma\rfloor$ the Erd\H os--Tur\'an inequality~\cite{ET} bounds the discrepancy by a constant times
\[
 \frac{\mathcal A_{\bu}}{K_0+1}+\sum_{h=1}^{K_0}\frac{|S(h)|}{h}.
\]
Using $\mathcal A_{\bu}\ll HV_0$ in the first term and summing the harmonic series in the second gives \eqref{discbound}.
\end{proof}

\subsection{How far beyond the interval}
The size of $M$ relative to $X$ is constrained from both sides. If $M$ is only comparable to $X$, the divisor does not give the fixed excess required in \eqref{target}. If $M/X$ grows too fast, the interval of acceptable residues becomes shorter than the discrepancy bound can detect. A third requirement is room to recover the $k+1$ logarithms lost in \eqref{population}. Define
\begin{equation}\label{beta}
 \beta_i=1-\tfrac32 e_i,\qquad
 \Gamma=d+\sum_{i=1}^k\beta_i,\qquad
 \omega_*=\frac{\sigma}{100(k+1)} .
\end{equation}
For each large $X$ use \emph{all} dyadic $H=2^{m}$ with
\begin{equation}\label{dyad}
 \Gamma-\sigma/6\le\frac{\log X}{\log H}\le\Gamma-\sigma/8 ;
\end{equation}
the admissible $m$ form an interval of length
\[
 \frac{\log X}{\log 2}\Big(\frac1{\Gamma-\sigma/6}-\frac1{\Gamma-\sigma/8}\Big)\gg_f\log X .
\]
For each such $H$ and each $i$, pack consecutive disjoint intervals of ratio $1+\lambda$ into
\begin{equation}\label{pack}
 [H^{\beta_i-\omega_*},H^{\beta_i+\omega_*}] ,
\end{equation}
and let $B_i$ run over their left endpoints. This gives $\lfloor 2\omega_*\log H/\log(1+\lambda)\rfloor\gg_f\log H$ independent choices in each slot, and since $\omega_*<e_i/2$ every left endpoint is allowed by \eqref{scales}. Call a choice of $H$ and of one packed interval for each $i$ a \emph{box}.

In each box put $M_0=A_*H^dV_0$. From \eqref{shape}, $1.05(1+\lambda)^k<1.2$ and
\[
 \frac{\log(M_0/X)}{\log H}
 \in \big[\,\sigma/8-k\omega_*+o(1),\ \sigma/6+k\omega_*+o(1)\,\big]
\]
we obtain
\begin{equation}\label{Mscale}
 M_0\le M<1.2M_0,\qquad H^{\sigma/10}\le M_0/X\le H^{\sigma/4}.
\end{equation}
This narrow range allows a \emph{common} target interval for all the varying moduli,
\begin{equation}\label{Jcommon}
 J=[1.1X/M_0,\,1.5X/M_0]\subset[0,1),
\end{equation}
and every admissible pair with $n_0/M\in J$ has $1.1X\le n_0<1.8X$. Using a common interval avoids applying a discrepancy estimate to a target that depends on the point being counted.

By \eqref{population} and \eqref{Mscale}, the ratio of the error term in \eqref{discbound} to the main term is
\[
 \ll_f H^{-3\sigma/4}(\log H)^{k+2}=o(1).
\]
For each $\bu$ we therefore count $\gg_f (X/M_0)HV_0/(\log H)^{k+1}$ admissible representations, and summing over the $\gg_f H^{d-1}$ vectors gives, in one box,
\begin{equation}\label{onebox}
 \gg_f H^{d-1}\,\frac X{M_0}\,\frac{H V_0}{(\log H)^{k+1}}
 \asymp_f\frac{X}{(\log H)^{k+1}} .
\end{equation}
The $\gg(\log H)^k$ choices of packed intervals restore $k$ logarithms, and the $\gg\log X$ dyadic choices of $H$ restore the last one, since $\log H\asymp_f\log X$. This yields $\gg_f X$ \emph{representations}. It remains to control how many of them describe the same integer.

\subsection{Distinct integers}
For each representation $M\mid f(n_0)$ by \eqref{crt}. From \eqref{dyad} and \eqref{Mscale},
\begin{equation}\label{delta}
 M\ge X^{1+\delta},\qquad \delta=\frac{\sigma}{20\Gamma}>0 ,
\end{equation}
because $M/X\ge H^{\sigma/10}$ and $\log X/\log H<\Gamma$. All prime factors of $M$ are at most $X$, since $A(t)\asymp H^d<X$ and $p_i<X$ for large $H$; they also exceed $X^{\kappa/(2\Gamma)}$, by \eqref{goodt} and \eqref{scales}. The upper bound places $M$ inside $S_X(n_0)$; the lower bound controls multiplicities.

\begin{lemma}\label{mult}
Each integer $X<n\le2X$ arises as $n_0$ from $O_f(1)$ of the representations counted above, uniformly in $X$ and over all boxes.
\end{lemma}

\begin{proof}
Since $|f(n)|\ll_f X^d$, it has $O_f(1)$ prime factors, counted with multiplicity, above $X^{\kappa/(2\Gamma)}$. This bounds the number of possible $M$, ordered tuples $(p_1,\ldots,p_k)$ and quotients $A=M/B$, over all boxes at once.

A norm alone need not determine an ideal, but together with $n$ it does. In the order $\OO$,
\begin{equation}\label{idealeq}
 (t-b_{\bu})\OO=(A,\,an-r)\OO .
\end{equation}
Indeed $A$ and $an-r$ both vanish in the quotient by the left side, by Lemma~\ref{pole}. The quotient by the right side is additively generated by $1$, because $r\equiv an$ there, and it is killed by $A$, so it has at most $A$ elements. Containment and the exact index $A$ of the left side force equality. No unique factorization of ideals in the possibly nonmaximal order is used.

Two generators of this nonzero principal ideal differ by a unit of $\OO$. By \eqref{shape} each generator has absolute value $\asymp H\asymp_fA^{1/d}$ at every archimedean embedding, so the ratio lies in a fixed bounded subset of the embedding space. The image of $\OO$ there is discrete, so only $O_f(1)$ units occur. Each generator $t-b_{\bu}$ determines $t$ and $\bu$ through the power basis. Finally, the ranges $(0.9H,1.1H)$ of the first coordinate of $\bu$ are disjoint for distinct dyadic $H$, and for fixed $H$ and $i$ the packed intervals are disjoint, so the box is determined as well.
\end{proof}

\subsection{Proof of Theorem~\ref{main}}
Combining \eqref{onebox}, the count of boxes and Lemma~\ref{mult} gives
\begin{equation}\label{excess}
 \#\Big\{X<n\le2X:\ \prod_{p\le X}p^{v_p(f(n))}\ge X^{1+\delta}\Big\}
 \gg_f X.
\end{equation}
Choose $\xi>0$ so small that \eqref{target} holds for every large $X$. Proposition~\ref{balance} gives Theorem~\ref{main} with
\[
 c_f=\frac{\xi\delta}{4(d-1)},\qquad \eta_f=\frac{\xi\delta}{4},
\]
after enlarging the threshold for $X$. The integers counted in \eqref{excess} have $L\ge1+\delta$, while the large prime factor is found on integers with $L\le1-\xi\delta/2$; the two sets are disjoint, although some integers of the first set may have a large prime factor for other reasons. \qed

\section{Comparisons}\label{sec:analogies}

The comparisons in this section explain the choices made in the proof. None of them supplies an estimate used in Sections~\ref{sec:mass}--\ref{sec:count}.

\subsection{Nash's iteration}\label{sec:nash}
Nash's embedding theorem~\cite{Nash} solves the underdetermined nonlinear system $\partial_iu\cdot\partial_ju=g_{ij}$ by perturbation. Working in a space of high enough dimension makes the linearized system solvable by pointwise linear algebra; the price is a loss of derivatives at each step, which Nash offset by smoothing operators whose parameters are adjusted along the iteration. Moser~\cite{Moser} isolated the scheme, now called Nash--Moser iteration. The auxiliary primes $p_1,\ldots,p_k$ were introduced by the author with this picture in mind, as additional directions in which the constraint \eqref{eq:goal} can be satisfied. The correspondence can be followed step by step through the proof.

\begin{enumerate}[leftmargin=*, label=\textup{(\arabic*)}]
\item \emph{Enlarge the family.} Each prime adds a choice and a constraint in \eqref{crt}. Reciprocity splits the constraint into a periodic weight \eqref{local} and a reciprocal factor in \eqref{long}. Before passing to Fourier coefficients there is no reason to expect any gain from the extra congruence.
\item \emph{Relax where positivity is available.} The square \eqref{gensquare} is a sum of nonnegative terms, which allows the enlargement from primes to integers while retaining $(b,q)=1$ and the size range. The enlargement is useful because a signed difference determines an integer modulus uniquely.
\item \emph{Recover structure in the relaxed problem.} In \eqref{diff1} the numerator $y-x$ removes exactly one $b$. In \eqref{secondG} periodicity lets the other primes forget its integer value. Lemma~\ref{separate} returns the variables to product ranges. One active prime fewer, one reciprocal more, and still a single product phase.
\item \emph{Choose the losses from the end.} The terminal number of variables and the saving come from \eqref{Bdest}; they fix how small $e_k$ must be. Inequality \eqref{balancecost} bounds the losses affordable earlier, and \eqref{Mscale} spends only part of the resulting saving on the size of the divisor.
\end{enumerate}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.8cm}>{\raggedright\arraybackslash}p{7.6cm}@{}}
\toprule
Nash--Moser & present argument\\
\midrule
extra ambient dimensions & auxiliary primes of degree one\\
linearized equation solved pointwise & local constraint removed by Cauchy--Schwarz over residues\\
loss of derivatives & loss $H/B_i$ from enumerating $j$, and a square root\\
smoothing parameter balancing loss and gain & scale $B_i$ balancing diagonal and off-diagonal\\
infinitely many steps, quadratic convergence & $k$ steps, each halving the saving\\
parameters increase along the iteration & exponents $e_i$ chosen backwards, ratio $32$\\
\bottomrule
\end{tabular}
\medskip
\caption{A dictionary between the two iterations; the right column contains everything that is actually used.}
\label{tab:nash}
\end{table}

In this sense the construction is an iteration in Nash's spirit: add freedom, relax a constraint, and optimize the scales. The descent takes place in a family of exponential sums, not in the number of variables of the original congruences. There is no smoothing operator on a scale of Banach spaces, no inverse function theorem and no Newton step; on the contrary, the square in \eqref{rec} costs a square root at every stage. We make no claim of priority for the use of auxiliary primes in number theory.

\subsection{Positivity, relaxation and heat content}\label{sec:positivity}
The relaxation in \eqref{gensquare} rests on positive definiteness. For each $b$,
\[
 \sum_{c\bmod b}\Big|\sum_{x\equiv c\,(b)}L_b(x)\Big|^2=\sum_{x,y}L_b(x)\ol{L_b(y)}\,\one_{b\mid y-x},
 \qquad \one_{b\mid\Delta}=\frac1b\sum_{l\bmod b}\e_b(l\Delta),
\]
so each term is the quadratic form of $L_b$ against a positive definite kernel, and adding values of $b$ can only increase the total. The same structure underlies a classical route to the isoperimetric inequality. For $E\subset\R^n$ of finite volume and perimeter let $E^*$ be the ball of equal volume and
\[
 K_t(x)=(4\pi t)^{-n/2}\exp(-|x|^2/(4t)),\qquad
 Q_t(E)=\int_{E\times E}K_t(x-y)\dd x\dd y .
\]
The Brascamp--Lieb--Luttinger rearrangement inequality~\cite[Theorem~3.4]{BLL}, applied to the nonnegative functions $\one_E(x)$, $\one_E(y)$ and $K_t(x-y)$, gives $Q_t(E)\le Q_t(E^*)$. Since $\int K_t=1$, the quantity $|E|-Q_t(E)$ is the heat that has left $E$ by time $t$, and the short-time formula \cite[Theorem~3.3]{Heat} gives
\[
 P(E)=\lim_{t\downarrow0}\sqrt{\pi/t}\,\big(|E|-Q_t(E)\big)\ \ge\ P(E^*).
\]
In both settings a positive kernel measures how much mass stays correlated with itself: the diagonal term of the Cauchy--Schwarz inequality plays the part of $|E|$. The analogy ends there. In the heat-content argument the kernel is integrated against nonnegative functions; in \eqref{Bdest} taking absolute values first makes the kernel identically one and destroys all cancellation. Calling Bourgain's bound a form of rearrangement or Brascamp--Lieb inequality would require a reduction or a common extremal problem, which we do not have.

\subsection{Dimension counts and Brascamp--Lieb inequalities}\label{sec:dimension}
Classical Brascamp--Lieb inequalities~\cite{BL,BCCT} bound integrals of products along surjective linear maps $B_j:\R^n\to\R^{n_j}$,
\[
 \int_{\R^n}\prod_j f_j(B_j x)^{c_j}\dd x
 \le C\prod_j\Big(\int_{\R^{n_j}}f_j\Big)^{c_j},
\]
and the constant is finite exactly when the scaling condition $n=\sum_jc_jn_j$ holds together with $\dim V\le\sum_jc_j\dim B_jV$ for all subspaces $V$ \cite[Theorem~1.15]{BCCT}. The coordinate case is the Loomis--Whitney inequality~\cite{LW}: for $E\subset\R^n$ with coordinate projections $\pi_jE$ onto the hyperplanes $x_j=0$,
\[
 |E|^{n-1}\le\prod_{j=1}^n|\pi_jE| ,\qquad c_j=\frac1{n-1}.
\]
Since $|\pi_jE|\le P(E)/2$ for a bounded set with Lipschitz boundary, it implies $|E|^{(n-1)/n}\le P(E)/2$, an isoperimetric inequality with a nonsharp constant. The exponents move with the dimension: $c_j=1/(n-1)$ decreases and the isoperimetric exponent $(n-1)/n$ tends to one. Multilinear Kakeya inequalities~\cite{BCT,Guth} replace exact coordinate directions by transversal families of tubes, and in the coordinate case they reduce to Loomis--Whitney.

In the arithmetic setting the dimension is the number of interval variables, and the role of the scaling condition is played by an elementary count. Suppose the sets consist of units, as in Lemma~\ref{terminal}. Split the factors into two nonempty groups and let $\alpha,\beta$ be the distributions of the two group products for independent uniform choices, extended by zero to $\Z/m\Z$. For a unit $\xi$, Cauchy--Schwarz and Parseval give
\begin{equation}\label{bilinear}
 \abs{\sum_{u,v}\alpha(u)\beta(v)\e_m(\xi uv)}
 \le \|\alpha\|_2
 \Big(\sum_{u\bmod m}\abs{\sum_v\beta(v)\e_m(\xi uv)}^2\Big)^{1/2}
 =m^{1/2}\|\alpha\|_2\|\beta\|_2 ,
\end{equation}
with norms for counting measure; $\|\alpha\|_2^2$ is the collision probability of two independent products from the first group.

\begin{lemma}\label{dimcount}
Suppose every set has at most $H$ elements, and the two groups contain $r_1$ and $r_2$ sets. If $H^{r_1+r_2}\le m$, then the right side of \eqref{bilinear} is at least one; that is, \eqref{bilinear} is no better than the trivial bound.
\end{lemma}

\begin{proof}
The support of $\alpha$ has at most $\min(H^{r_1},m)$ points, so $\|\alpha\|_2^2\ge\max(H^{-r_1},m^{-1})$, and similarly for $\beta$. If $H^{r_1+r_2}\le m$ then $H^{r_i}\le m$ for both $i$, and $m^{1/2}\|\alpha\|_2\|\beta\|_2\ge(m H^{-r_1-r_2})^{1/2}\ge1$.
\end{proof}

With $m\asymp H^{D'}$ the number of variables must therefore exceed $D'$ before even the flattest bilinear argument can succeed. Here $D'=\log m/\log H$ lies between $D-1/2$ and $D+1$ in Lemma~\ref{terminal}. This explains why the iteration must create many variables, roughly $D=\binom d2$ of them at least, and why $k$ grows with the degree. A flat bound of the type \eqref{bilinear} would require $\|\alpha\|_2\|\beta\|_2\le m^{-1/2-\varepsilon}$, and we have not deduced this from \eqref{nc}; the input actually used is Bourgain's oscillatory estimate. Young's inequality $\|u*v\|_2\le\|u\|_1\|v\|_2$ for multiplicative convolutions alone guarantees no strict improvement.

The non-concentration condition \eqref{nc} is the counterpart of the subspace condition. The proper ideals $v\Z/m\Z$ are the substructures of the ring $\Z/m\Z$, and \eqref{nc} asks that no coset of such an ideal carry more than a $v^{-\gamma}$-fraction of a set, that is, that the reduction of the set modulo $v$ have ``dimension'' at least $\gamma$. The example after Theorem~\ref{Bourgain} is the arithmetic counterpart of a family concentrated on a subspace. Table~\ref{tab:dim} summarizes how the relevant indices change with the dimension.

\newpage
\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{5.8cm}@{}}
\toprule
 & Loomis--Whitney in $\R^n$ & terminal sum, modulus $m\asymp H^{D'}$\\
\midrule
ambient dimension & $n$ & $D'=\log m/\log H\approx D=\binom d2$\\
pieces & $n$ projections, each of dimension $n-1$ & $k+1$ sets $\{(x-s)^{-1}\}$, each of dimension $1$\\
scaling condition & $\sum_jc_j(n-1)=n$ & $k+1>D'$ necessary for \eqref{bilinear}\\
forbidden concentration & on proper subspaces & on cosets of ideals $v\Z/m\Z$, $v>m^{\epsilon_0}$\\
exponent & $c_j=\frac1{n-1}$; isoperimetric $\frac{n-1}n$ & $\gamma=\frac1{4(D+1)}$, then $\tau,r_*$; saving $\sigma\approx\zeta\,32^{-k}$\\
\bottomrule
\end{tabular}
\medskip
\caption{Indices as functions of the dimension. The left column is classical; the right column records the quantities in Lemma~\ref{terminal} and Proposition~\ref{elim}. The correspondence between the columns is an analogy, not a reduction.}
\label{tab:dim}
\end{table}

Three different facts in the argument might be called independence, and they should not be confused. The Chinese remainder theorem separates the congruences for a fixed coprime tuple. The conventions \eqref{slots} control how the local weights depend on that tuple. Condition \eqref{nc} controls how the final sets project modulo large divisors. None of these is a lower bound for a Kakeya-type determinant, and the first does not imply the others.


\begin{thebibliography}{MPPP07}
\setlength{\baselineskip}{10.1pt}

\bibitem[BCCT08]{BCCT} J. Bennett, A. Carbery, M. Christ and T. Tao, \emph{The Brascamp--Lieb inequalities: finiteness, structure and extremals}, Geom. Funct. Anal. \textbf{17} (2008), 1343--1415. \DOI{10.1007/s00039-007-0619-6}.

\bibitem[BCT06]{BCT} J. Bennett, A. Carbery and T. Tao, \emph{On the multilinear restriction and Kakeya conjectures}, Acta Math. \textbf{196} (2006), 261--302. \DOI{10.1007/s11511-006-0006-4}.

\bibitem[BR26]{BR} A. Bharadwaj and B. Rodgers, \emph{Large prime factors of well-distributed sequences}, Canad. Math. Bull., published online 2026. \DOI{10.4153/S0008439526101982}. See also \arx{2402.11884}.

\bibitem[Bou07]{B07} J. Bourgain, \emph{Sum--product theorems and exponential sum bounds in residue classes for general modulus}, C. R. Math. Acad. Sci. Paris \textbf{344} (2007), 349--352. \DOI{10.1016/j.crma.2007.01.019}.

\bibitem[Bou08]{B08} J. Bourgain, \emph{The sum-product theorem in $\Z_q$ with $q$ arbitrary}, J. Anal. Math. \textbf{106} (2008), 1--93. \DOI{10.1007/s11854-008-0044-2}.

\bibitem[BG14]{BG} J. Bourgain and M. Z. Garaev, \emph{Kloosterman sums in residue rings}, Acta Arith. \textbf{164} (2014), 43--64. \DOI{10.4064/aa164-1-4}. See also \arx{1309.1124}.

\bibitem[BL76]{BL} H. J. Brascamp and E. H. Lieb, \emph{Best constants in Young's inequality, its converse, and its generalization to more than three functions}, Adv. Math. \textbf{20} (1976), 151--173. \DOI{10.1016/0001-8708(76)90184-5}.

\bibitem[BLL74]{BLL} H. J. Brascamp, E. H. Lieb and J. M. Luttinger, \emph{A general rearrangement inequality for multiple integrals}, J. Funct. Anal. \textbf{17} (1974), 227--237. \DOI{10.1016/0022-1236(74)90013-5}.

\bibitem[DM25]{DM} C. Dartyge and J. Maynard, \emph{On the largest prime factor of quartic polynomial values: the cyclic and dihedral cases}, J. Eur. Math. Soc., published online 2025. \DOI{10.4171/JEMS/1586}. See also \arx{2212.03381}.

\bibitem[DI82]{DI82} J.-M. Deshouillers and H. Iwaniec, \emph{On the greatest prime factor of $n^2+1$}, Ann. Inst. Fourier (Grenoble) \textbf{32} (1982), no.~4, 1--11. \DOI{10.5802/aif.891}.

\bibitem[Erd52]{Erd52} P. Erd\H os, \emph{On the greatest prime factor of $\prod_{k=1}^{x}f(k)$}, J. London Math. Soc. \textbf{27} (1952), 379--384.

\bibitem[Erd65]{Erd} P. Erd\H os, \emph{Extremal problems in number theory}, in: Proc. Sympos. Pure Math. \textbf{8}, Amer. Math. Soc., Providence, RI, 1965, 181--189.

\bibitem[ET48]{ET} P. Erd\H os and P. Tur\'an, \emph{On a problem in the theory of uniform distribution, I, II}, Nederl. Akad. Wetensch. Proc. \textbf{51} (1948), 1146--1154 and 1262--1269.

\bibitem[Erm26]{Erm} I. Ermoshin, \emph{The largest prime factor of an irreducible cubic polynomial}, Comb. Number Theory \textbf{15} (2026), 193--216. \DOI{10.2140/cnt.2026.15.193}. See also \arx{2602.03642}.

\bibitem[GM25]{GM} L. Grimmelt and J. Merikoski, \emph{On the greatest prime factor and uniform equidistribution of quadratic polynomials}, preprint (2025). \arx{2505.00493v2}.

\bibitem[Gut10]{Guth} L. Guth, \emph{The endpoint case of the Bennett--Carbery--Tao multilinear Kakeya conjecture}, Acta Math. \textbf{205} (2010), 263--286. \DOI{10.1007/s11511-010-0055-6}.

\bibitem[HB78]{HB78} D. R. Heath-Brown, \emph{Hybrid bounds for Dirichlet $L$-functions}, Invent. Math. \textbf{47} (1978), 149--170. \DOI{10.1007/BF01578069}.

\bibitem[HB01]{HB} D. R. Heath-Brown, \emph{The largest prime factor of $X^3+2$}, Proc. London Math. Soc. (3) \textbf{82} (2001), 554--596. \DOI{10.1112/plms/82.3.554}.

\bibitem[Hoo67]{Hoo67} C. Hooley, \emph{On the greatest prime factor of a quadratic polynomial}, Acta Math. \textbf{117} (1967), 281--299. \DOI{10.1007/BF02395047}.

\bibitem[Hu26]{Hu26} X. Hu, \emph{Power improvements: maxima of sine sums, the circle and divisor problems, and point-to-point geodesic counting on translation surfaces}, preprint (2026). \arx{2612.02554}.

\bibitem[HJ26]{HJ26} X. Hu and Y. Jing, \emph{Near optimal gap in the Lonely Runner Conjecture}, preprint, 2026, \arx{2610.23790}.

\bibitem[Irv15]{Irv15} A. J. Irving, \emph{The largest prime factor of $X^3+2$}, Acta Arith. \textbf{171} (2015), 67--80. \DOI{10.4064/aa171-1-5}.

\bibitem[LO77]{LO} J. C. Lagarias and A. M. Odlyzko, \emph{Effective versions of the Chebotarev density theorem}, in: \emph{Algebraic Number Fields}, A. Fr\"ohlich (ed.), Academic Press, London, 1977, 409--464.

\bibitem[Li25]{Li} R. Li, \emph{On the largest prime factor of quadratic polynomials}, preprint, 31 May 2025, Theorem~1.1. \arx{2406.07575v2}.

\bibitem[LW49]{LW} L. H. Loomis and H. Whitney, \emph{An inequality related to the isoperimetric inequality}, Bull. Amer. Math. Soc. \textbf{55} (1949), 961--962. \DOI{10.1090/S0002-9904-1949-09320-5}.

\bibitem[Mer23]{Mer23} J. Merikoski, \emph{On the largest prime factor of $n^2+1$}, J. Eur. Math. Soc. \textbf{25} (2023), 1253--1284. \DOI{10.4171/JEMS/1216}.

\bibitem[MPPP07]{Heat} M. Miranda Jr., D. Pallara, F. Paronetto and M. Preunkert, \emph{Short-time heat flow and functions of bounded variation in $\R^N$}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{16} (2007), 125--145. \DOI{10.5802/afst.1142}.

\bibitem[Mos61]{Moser} J. Moser, \emph{A new technique for the construction of solutions of nonlinear differential equations}, Proc. Natl. Acad. Sci. USA \textbf{47} (1961), 1824--1831. \DOI{10.1073/pnas.47.11.1824}.

\bibitem[Nas56]{Nash} J. Nash, \emph{The imbedding problem for Riemannian manifolds}, Ann. of Math. (2) \textbf{63} (1956), 20--63. \DOI{10.2307/1969989}.

\bibitem[Ran26]{Ran} Ranbaixin (maintainer), \emph{Large prime factors of products of irreducible polynomial values}, \href{https://github.com/Ranbaixin/prime-factors-polynomial-products/blob/4df21b3a94838b5ba36297190a61d07338449be1/PAPER.md}{preprint, 17 December 2026}. Argument and manuscript by OpenAI Codex. See also the \href{https://github.com/Ranbaixin/erdos-976-lean/blob/a9ffae6db6932f2a17d385aaae00c449408ad610/README.md}{Lean formalization of a finite estimate in \S4}.

\bibitem[Sut21]{Dir} A. V. Sutherland, \emph{Dirichlet $L$-functions and primes in arithmetic progressions}, lecture notes, MIT 18.785 Number Theory I, Fall 2021, Lecture~18.

\bibitem[Ten90]{Ten} G. Tenenbaum, \emph{Sur une question d'Erd\H os et Schinzel, II}, Invent. Math. \textbf{99} (1990), 215--224. \DOI{10.1007/BF01234418}.

\bibitem[WP26]{WP} P. Wu and Q. Peng, \emph{Large prime factors and almost-prime values of $n^2+1$ via divisor switching and composite-detection sieves}, preprint, version 2.0.0 (2026). \DOI{10.5281/zenodo.25060256}.

\end{thebibliography}
\end{document}